\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{lmodern}
\usepackage{amsmath,amsthm,amssymb,mathtools,booktabs,microtype,xcolor}
\usepackage[margin=24mm,headheight=15pt]{geometry}
\usepackage{fancyhdr}
\definecolor{ink}{RGB}{15,75,86}
\usepackage[colorlinks=true,allcolors=ink]{hyperref}
\newtheorem{theorem}{Theorem}\newtheorem{lemma}[theorem]{Lemma}

\allowdisplaybreaks\emergencystretch=2em

\usepackage{tikz}
\hypersetup{pdftitle={No three in line on a checkerboard: fractional optima, rounding obstructions and an integer construction},pdfauthor={Jiahe Ying}}
\newcommand{\one}{\mathbf{1}}
\newcommand{\R}{\mathbb R}
\newcommand{\norm}[1]{\left\lVert#1\right\rVert}
\newcommand{\abs}[1]{\left|#1\right|}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries No three in line on a checkerboard\par}
\vspace{4pt}
{\large Fractional optima, rounding obstructions and an integer construction\par}
\vspace{11pt}
{\large Jiahe Ying\par}
\vspace{3pt}
{\small School of Physics, Peking University\\
\href{mailto:2300012440@stu.pku.edu.cn}{\texttt{2300012440@stu.pku.edu.cn}}\par}
\end{center}
\begin{abstract}
How many points of one colour of an $n\times n$ checkerboard can be chosen
without three on a line? We first allow fractional weights, with total weight
at most two on each line. For either colour the maximum is
$\alpha n+O(n^{-1})$, where $\alpha=1.5768233968\ldots$ is the constant in
Prellberg's checkerboard conjectures. The same estimate holds if only rows,
columns and the two principal diagonal directions are constrained. The proof
constructs a density with prescribed projections and certifies it by finite
integer calculations. For every fixed finite family containing those four
directions, integral sets attain $\alpha n+o(n)$. Yet on a set of side
lengths of lower density greater than $0.00155$, even four directions
exclude the floor of the all-line fractional optimum. With all lines
constrained, an ordered construction gives a lower limiting ratio greater
than $1.139321821911$. Whether the integral ratio tends to $\alpha$ remains open.
\end{abstract}

\section{What is lost by requiring whole points?}\label{sec:overview}
Choose one colour $\epsilon\in\{0,1\}$ and keep the sites
\[
 \mathcal B_{n,\epsilon}=\{(i,j)\in\{0,\ldots,n-1\}^2:i+j\equiv\epsilon\pmod2\}.
\]
A line has capacity two. An integral selection uses distinct sites.
A fractional packing assigns a nonnegative weight to each site and obeys
the same capacity bound. Call the rows, columns and diagonals of slopes
$\pm1$ the \emph{basic} lines. Write $L_4$ for the fractional maximum
on the basic lines and $L_{\rm all}$ for the fractional maximum on all
lines with a unit cap per site. The estimates for $L_4$ hold with or
without the unit cap. Write $M_4$ and $D_\epsilon$ for the respective
integer maxima. Put $D_{\rm mono}=\max_\epsilon D_\epsilon$.

\begin{center}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Lines constrained&Fractional maximum&Integer maximum\\
\midrule
Four basic directions&$L_4=\alpha n+O(1/n)$&$M_4=\alpha n+o(n)$\\[2pt]
All directions&$L_{\rm all}=\alpha n+O(1/n)$&
$1.139321821911\,n<D_\epsilon\le M_4$\\
\bottomrule
\end{tabular}
\end{center}
The inequalities hold for all sufficiently large $n$.
The constant $\alpha$ is the middle real root of
\[
 401z^3-1744z^2+2240z-768=0.
\]
The distinction between the columns already matters at $n=3072$.
Both fractional optima equal $4844.00101047\ldots$, yet even the four
basic directions allow at most $4843$ sites. A count in four corner squares
would have to be both at least $4064$ and at most $4063$.
Section~\ref{r-sec:3072} gives a finite check independent of the limiting construction.

\clearpage
\subsection*{The two conjectures}
Prellberg \cite{pre} gave the continuum dual bound. Aujla, Prellberg
and Sandhu \cite{aps} transferred this bound to both colours of the
finite board. The missing direction for the fractional problem was
to attain the bound. Our first step gives the following result.
\begin{theorem}\label{thm:main}
For either colour,
\[
 L_4(n,\epsilon)=\alpha n+O(1),\qquad
 M_4(n,\epsilon)=\alpha n+o(n).
\]
The first conclusion holds also with a unit cap at each site.
\end{theorem}
The fractional assertion proves Conjecture~1 of \cite{pre}.
Theorems~\ref{thm:all} and~\ref{r-th:reflect} extend it to every direction
and reduce the error to $O(1/n)$. For integer sets, Theorem~\ref{thm:all}
covers any \emph{fixed finite} family containing the basic directions.
Its error depends on that family. Prellberg's Conjecture~2 asks for
whether $D_{\rm mono}(n)/n\to\alpha$ when all directions are imposed together.
The fixed-family result leaves this question open.

\subsection*{How the proofs fit together}
\paragraph{Attaining the fractional bound.}
Fold the board along its symmetries. The four projections of a
two-dimensional measure then occur in two pairs. We prescribe the
\emph{sum} of the two diagonal distributions, leaving room to adjust
the individual distributions. A second-moment identity explains the
cubic for $\alpha$. Sections~\ref{sec:fold}--\ref{sec:field} construct
the measure by correcting an approximate solution. Section~\ref{sec:sample}
returns it to the lattice. Section~\ref{sec:all} controls the additional
directions and gives a bounded version for use at the boundary.

\paragraph{Why taking the floor can fail.}
The dual weights have a second use. Perturb them in two opposite
directions and the two inequalities constrain a count that must be
integral. Sections~\ref{r-sec:rigidity}--\ref{r-sec:round} derive the
inequalities. Section~\ref{r-sec:reflect} controls the cost of returning
mass near the edge of the board. Section~\ref{r-sec:conseq} combines
these estimates. A loss of a bounded number of sites is compatible
with either answer to the asymptotic question.

\paragraph{Constructing an actual set.}
Section~\ref{sec:wave} can be read independently. It adapts the ordered
sweep of Prellberg \cite{wave} to one colour and uses nested ellipses
\cite{uyar}. Appendix~\ref{app:conic} treats a different construction
in which all selected sites reduce to a single conic modulo a prime.
It gives an exact asymptotic comparison in windows of up to four periods.

\paragraph{Checking the computations.}
The numerical data and verification programs accompany the TeX source.
Appendix~\ref{app:check} identifies the data for each result. All
logarithms are natural. Local coordinates and auxiliary constants
are defined where they are used.

\clearpage
\section{Two pieces of a folded packing}\label{sec:fold}
We work first on the unit square. After folding by its eight symmetries,
a point has the form $(u/2,v/2)$ with $0\le v\le u\le1$.
The folded diagonal coordinates are $s=(u+v)/2$ and $t=1-(u-v)/2$.
The goal is to fill most of the $u,v$ range at unit combined density,
while filling exactly $[p,1]$ in the $s,t$ range. The outer component
will cover the two ends of this last interval. A middle component
fills the gap.

Use the unique root $r\in(1.09601539141757,1.09601539141758)$ of
$12r^3-12r^2-4r+3=0$. Define
\[
 h=r-1,\quad a=r-\frac1{2r},\quad b=r+\frac1{2r},\quad
 w=\frac1{4r-2+a},\quad p=wa,\quad \beta=2wh .
\]
Then $c=p+w$, $d=1-w$, $d-c=2\beta$, $c+d=1+p$,
$e=p-\beta/2$, $f=p+\beta/2$, $g=p+wb=2w+\beta$.
Thus $4(w+\beta)=2(1-p)=\alpha$ by substitution in the cubic.
For example $0.21158<p<0.21160$, $0.5422<c<0.5424$,
$0.0633<\beta<0.0638$ and $0.724<g<0.726$.
Write $Z=[-a,-h]\cup[h,b]$. The crucial moment identities are
\begin{equation}\label{eq:mom}
 |Z|=2,\qquad \int_Z z\,dz=1,\qquad \int_Z z^2\,dz=4/3.
\end{equation}
Indeed $a+b-2h=2$, $b^2-a^2=2$, and
$a^3+b^3-2h^3=4$ is precisely the equation for $r$.

\begin{lemma}\label{lem:couple}
There is a probability density on $[0,1]^2$ whose random pair $(X,Y)$
has uniform marginals and satisfies
\begin{equation}\label{eq:C}
 \mathcal L(X-Y)+\mathcal L(X+Y)=\one_Z(z)\,dz .
\end{equation}
\end{lemma}
We first deduce the packing from this lemma. Its proof occupies
Sections~\ref{sec:eq}--\ref{sec:field}.

On $0\le s\le t\le1$, $s+t\ge1$, put
$u=1+s-t$ and $v=s+t-1$. Use the following two measures.

\textbf{Outer component.} Give $(s,t)=(p+wX,1-wY)$ mass $w$.
The sum of the $s,t$ projections is Lebesgue measure on
$[p,c]\cup[d,1]$. Since $u=p+w(X+Y)$ and $v=p+w(X-Y)$, the sum of
the $u,v$ projections is Lebesgue measure on $[0,e]\cup[f,g]$.
In particular $v\ge0$ almost surely.

\textbf{Middle component.} Take unit vectors $z_1,z_2$ in $\R^3$ with
$z_1\cdot z_2=-7/8$, and a uniformly random $U$ on the unit sphere.
Sort the two numbers $(c+d)/2+\beta z_i\cdot U$ into $s\le t$.
Give this law mass $\beta$. Projection of normalized spherical area on
a unit vector is uniform on $[-1,1]$, by the area element
$d\theta\,d(\cos\varphi)$. The sum of the $s,t$ projections is therefore
Lebesgue measure on $[c,d]$. Moreover
\[
 v=p+\beta(z_1+z_2)\cdot U,\qquad
 u=1-\beta\abs{(z_1-z_2)\cdot U}.
\]
The two vector lengths are $1/2$ and $\sqrt{15}/2$. Thus $v$ has
mass density one on $[e,f]$ and $u$ has mass density $2/\sqrt{15}$ on
$[1-\beta\sqrt{15}/2,1]$, strictly above $g$.

Let $\mu$ be their sum, of mass $\alpha/4$. Map to $(u/2,v/2)$,
average over all eight square symmetries and multiply by four. Call the
result $\nu$ on the unit square, with coordinates $\xi,\eta$. Each axis
projection is the sum of the images of the combined $u,v$ measure
under $z\mapsto z/2$ and $z\mapsto1-z/2$, with disjoint interiors.
Its density is at most two. The projection under $\xi+\eta$ is the
combined $s,t$ measure plus its reflection about one. Its density
is at most one. Reflection gives the same bound for $\xi-\eta$.
The mass is $\alpha$. Integrating the continuum dual inequality of
\cite{pre} against the folded measure also proves equality for its
continuum dual optimum.

\section{An equation for the marginals}\label{sec:eq}
The task is to solve $Tq=\one$ for a nonnegative density $q$.
We first establish a bound for correcting an error in the three
marginals. Then a finite computation will show that the necessary
correction is smaller than the available margin of positivity.
Put $D=X-Y$, $P=X+Y$ and
\[
 \Omega=\{(X,Y)\in[0,1]^2:\ D\in[-a,-h]\cup[h,1],\ h\le P\le b\}.
\]
Figure~\ref{fig:coupling} shows the two supports. We use Lebesgue measure on $\Omega$ and on the disjoint union
$E=[0,1]_X\sqcup[0,1]_Y\sqcup Z$. The two components of $Z$ are
denoted by $-$ and $+$. Define $T:L^2(\Omega)\to L^2(E)$ by taking the
two axis densities and the \emph{sum} of the two diagonal densities.
Its adjoint is
\[
 T^*F=F_X(X)+F_Y(Y)+F_Z(D)+F_Z(P).
\]
\begin{figure}[tb]
\centering
\definecolor{tealpatch}{RGB}{31,127,133}
\definecolor{bluepatch}{RGB}{47,95,156}
\definecolor{goldpatch}{RGB}{209,120,37}
\begin{tikzpicture}[x=5.6cm,y=5.6cm,font=\small]
\fill[ink!3] (0,0) rectangle (1,1);
\draw[dashed,ink!35] (0,0)--(1,1);
\filldraw[fill=tealpatch!24,draw=tealpatch,line width=.6pt] (-0.0000000,0.6398174) -- (-0.0000000,0.0960154) -- (0.7280990,0.8241144) -- (0.5522134,1.0000000) -- (0.3601826,1.0000000) -- cycle;
\filldraw[fill=bluepatch!24,draw=bluepatch,line width=.6pt] (0.0960154,-0.0000000) -- (1.0000000,0.0000000) -- (1.0000000,0.5522134) -- (0.8241144,0.7280990) -- cycle;
\node[tealpatch!70!black] at (.29,.65) {$D\le -h$};
\node[bluepatch!70!black] at (.68,.30) {$D\ge h$};
\draw[ink] (0,0) rectangle (1,1);
\node[below] at (.5,0) {$X$};
\node[left] at (0,.5) {$Y$};
\node[above,ink] at (.5,1.02) {\textbf{A}\quad Coupling domain $\Omega$};
\begin{scope}[xshift=7.35cm]
\fill[ink!3] (0,0) rectangle (1,1);
\filldraw[fill=tealpatch!32,draw=tealpatch,line width=.35pt] (0.2115883,-0.0000000) -- (0.1216703,0.0899180) -- (0.3624535,0.0899180) -- (0.3624535,0.0317524) -- (0.3307011,-0.0000000) -- cycle;
\filldraw[fill=tealpatch!32,draw=tealpatch,line width=.35pt] (-0.0000000,0.2115883) -- (0.0899180,0.1216703) -- (0.0899180,0.3624535) -- (0.0317524,0.3624535) -- (-0.0000000,0.3307011) -- cycle;
\filldraw[fill=tealpatch!32,draw=tealpatch,line width=.35pt] (0.2115883,1.0000000) -- (0.1216703,0.9100820) -- (0.3624535,0.9100820) -- (0.3624535,0.9682476) -- (0.3307011,1.0000000) -- cycle;
\filldraw[fill=tealpatch!32,draw=tealpatch,line width=.35pt] (-0.0000000,0.7884117) -- (0.0899180,0.8783297) -- (0.0899180,0.6375465) -- (0.0317524,0.6375465) -- (-0.0000000,0.6692989) -- cycle;
\filldraw[fill=tealpatch!32,draw=tealpatch,line width=.35pt] (0.7884117,-0.0000000) -- (0.8783297,0.0899180) -- (0.6375465,0.0899180) -- (0.6375465,0.0317524) -- (0.6692989,-0.0000000) -- cycle;
\filldraw[fill=tealpatch!32,draw=tealpatch,line width=.35pt] (1.0000000,0.2115883) -- (0.9100820,0.1216703) -- (0.9100820,0.3624535) -- (0.9682476,0.3624535) -- (1.0000000,0.3307011) -- cycle;
\filldraw[fill=tealpatch!32,draw=tealpatch,line width=.35pt] (0.7884117,1.0000000) -- (0.8783297,0.9100820) -- (0.6375465,0.9100820) -- (0.6375465,0.9682476) -- (0.6692989,1.0000000) -- cycle;
\filldraw[fill=tealpatch!32,draw=tealpatch,line width=.35pt] (1.0000000,0.7884117) -- (0.9100820,0.8783297) -- (0.9100820,0.6375465) -- (0.9682476,0.6375465) -- (1.0000000,0.6692989) -- cycle;
\filldraw[fill=bluepatch!32,draw=bluepatch,line width=.35pt] (0.1216703,0.1216703) -- (0.2711447,0.2711447) -- (0.3624535,0.1798359) -- (0.3624535,0.1216703) -- cycle;
\filldraw[fill=bluepatch!32,draw=bluepatch,line width=.35pt] (0.1216703,0.1216703) -- (0.2711447,0.2711447) -- (0.1798359,0.3624535) -- (0.1216703,0.3624535) -- cycle;
\filldraw[fill=bluepatch!32,draw=bluepatch,line width=.35pt] (0.1216703,0.8783297) -- (0.2711447,0.7288553) -- (0.3624535,0.8201641) -- (0.3624535,0.8783297) -- cycle;
\filldraw[fill=bluepatch!32,draw=bluepatch,line width=.35pt] (0.1216703,0.8783297) -- (0.2711447,0.7288553) -- (0.1798359,0.6375465) -- (0.1216703,0.6375465) -- cycle;
\filldraw[fill=bluepatch!32,draw=bluepatch,line width=.35pt] (0.8783297,0.1216703) -- (0.7288553,0.2711447) -- (0.6375465,0.1798359) -- (0.6375465,0.1216703) -- cycle;
\filldraw[fill=bluepatch!32,draw=bluepatch,line width=.35pt] (0.8783297,0.1216703) -- (0.7288553,0.2711447) -- (0.8201641,0.3624535) -- (0.8783297,0.3624535) -- cycle;
\filldraw[fill=bluepatch!32,draw=bluepatch,line width=.35pt] (0.8783297,0.8783297) -- (0.7288553,0.7288553) -- (0.6375465,0.8201641) -- (0.6375465,0.8783297) -- cycle;
\filldraw[fill=bluepatch!32,draw=bluepatch,line width=.35pt] (0.8783297,0.8783297) -- (0.7288553,0.7288553) -- (0.8201641,0.6375465) -- (0.8783297,0.6375465) -- cycle;
\filldraw[fill=goldpatch!62,draw=goldpatch!90!black] (0.5000000,0.1057942) ellipse [x radius=0.3443342cm,y radius=0.0889067cm];
\filldraw[fill=goldpatch!62,draw=goldpatch!90!black] (0.1057942,0.5000000) ellipse [x radius=0.0889067cm,y radius=0.3443342cm];
\filldraw[fill=goldpatch!62,draw=goldpatch!90!black] (0.5000000,0.8942058) ellipse [x radius=0.3443342cm,y radius=0.0889067cm];
\filldraw[fill=goldpatch!62,draw=goldpatch!90!black] (0.8942058,0.5000000) ellipse [x radius=0.0889067cm,y radius=0.3443342cm];
\draw[ink] (0,0) rectangle (1,1);
\node[below] at (.5,0) {$\xi$};
\node[left] at (0,.5) {$\eta$};
\node[above,ink] at (.5,1.02) {\textbf{B}\quad Unfolded support};
\end{scope}
\end{tikzpicture}
\caption{Both panels are unit squares. The two polygons are cut out by the allowed ranges of the sum and difference. The eight square symmetries copy their images into the corners. Four small orange ellipses supply the missing middle interval of the diagonal projections. Colours distinguish the components of the support.}
\label{fig:coupling}
\end{figure}
The maps are bounded by Cauchy--Schwarz on the fibres, whose projected
lengths are bounded. We seek $Tf=\one$ with $f\ge0$. Set $J=TT^*$.
The four vectors
\[
 (1,-1,0),\quad (2,0,-1),\quad(-2X,0,z),\quad
 (-2X^2,-2Y^2,z^2)
\]
are independent in $L^2(E)$ and annihilated by $T^*$. By \eqref{eq:mom}
their span $N$ is orthogonal to $\one$.

For clarity we specify all the integration geometry used below.
Let $V_i$ denote the coefficient vectors of $X,Y,D,P$ in that order. Write
$[i,j]=\det(V_i,V_j)$. Take each of the two polygons according to
the sign of $D$. For given $i\ne j$ in coordinates $t=V_i\cdot(X,Y)$,
$u=V_j\cdot(X,Y)$ the remaining forms have values
\[
 \frac{[k,j]t+[i,k]u}{[i,j]}.
\]
Intersect the intervals for all $k\ne i$ to obtain $[L(t),H(t)]$,
treated as empty if $H<L$. An output row $X$ or $Y$ uses its own
form on both polygons, a row $-$ uses $D$ on the negative polygon,
and a row $+$ uses $D$ on the positive polygon and $P$ on both.
For $D>1$ on the positive row the fibre is already empty by the
square constraints. These conventions apply up to sets of measure zero.

Writing $J=\ell I+K$ with $\ell I$ a multiplication operator, each
output form on each allowed polygon contributes to $K$ the three terms
\[
 \frac1{|[i,j]|}\int_{L(t)}^{H(t)}F_{j}(u)\,du\qquad (j\ne i),
\]
where both diagonal forms use $F_Z$ and an empty integral is zero.
For $\ell$ use the fibre length once for each such output form and
polygon, taking $j=Y$ for $i=X$ and $j=X$ otherwise. These determinants
have absolute value one. This is the change of variables formula.
The symmetric kernel of $K$ is bounded by 2, since the signs are
disjoint, there are at most two axis-to-diagonal terms, and the two
diagonal cross terms have weight $1/2$ each. Thus
$\norm{K}_{2\to\infty}\le4$ as $|E|=4$.

\begin{lemma}\label{lem:inverse}
Almost everywhere $\ell\ge0.17$, and on $N^\perp$,
$\langle JG,G\rangle\ge0.07\norm{G}_2^2$. Consequently if
$\norm{\one-JF}_\infty\le\rho$, there exists $G$ with
$J(F+G)=\one$ and $\norm{T^*G}_\infty\le 2720\rho$.
\end{lemma}
For the last claim invert $J$ on $N^\perp$ (coercivity gives closed
range and self-adjointness gives dense range there). The residual is
orthogonal to $N$, so $\norm{G}_2\le2\rho/0.07$. Then
\[
 \norm{G}_\infty\le(\rho+4\norm{G}_2)/0.17
\]
by the multiplication term. The same estimate holds with $\one$
replaced by any bounded target orthogonal to $N$.

\section{A finite certificate for the inverse}\label{sec:spec}
Here and in Section~\ref{sec:field} the verifier files are in
\texttt{main/}, with the common factor table in \texttt{audit/}.

In both certificates let $S=10^{12}$ and use proxy endpoints
\[
 a_0=639817418364/S,\quad h_0=96015391418/S,\quad b_0=2+2h_0-a_0 .
\]
Each differs from its true value by less than $\tau=2/S$, by the
isolating interval for $r$. All moment identities and the nullspace
argument refer to the true parameters.

\subsection{The matrix test}
Divide the four proxy components $X,Y,-,+$ into $240,240,131,349$
bins respectively. Round each internal boundary down to a multiple
of $1/S$. Their widths $w_i^0$ lie between $1/250$ and $\Delta=1/230$.
Use midpoint values $\ell_i^0$ and kernel values $K^0_{ij}$ in the
proxy geometry, including equality in all interval tests. Let $n_0=240$.
The file \texttt{spectral.py} verifies
\begin{equation}\label{eq:mat}
 \ell_i^0>0.19,\qquad
 M=\operatorname{diag}\left(\frac{\ell_i^0-0.15}{n_0 w_i^0}\right)
       +\frac{K^0+BB^{\mathsf T}}{n_0} \succeq 0
\end{equation}
for a $960\times4$ matrix $B$. Its alignment with the true null vectors
is immaterial. Specifically $B=P_0/10^4$ with integer entries in $P_0$.
For an integer matrix $C$, $Q=10^7$, the test is
\[
 \max_i\sum_j\left|(M-10^{-3}I-CC^{\mathsf T}/Q^2)_{ij}\right|
       <1/2000.
\]
Symmetry implies \eqref{eq:mat}. Floating point QR and Cholesky were used only
to propose $P_0,C$. The checker reads the fixed integer factors in
\texttt{factor.txt}. In the check $4S\ell_i^0$ and $2K^0_{ij}$ are integers.
Multiplication by $n_0Q^2$ leaves only the diagonal ratios to round
down, and one unit is added to the row error for that rounding.
A run gave a numerator $492024755581$ over $240\cdot10^{14}$,
and minimum $4S\ell_i^0=784789798012$.
The checks $|P_{0,ij}|\le10^5$ and $|C_{ij}|<2Q$ bound absolute
product sums by $4\cdot10^{10}$ and $960(2Q)^2$ respectively.
The checked gram entries have magnitude below $4Q^2$ before
multiplication by $240$. The three scaled matrix terms fit in signed
64-bit arithmetic, as do the checked error sums. The diagonal
division uses arbitrary-precision integers.

\subsection{Passage to the actual operator}
Move only the outermost boundaries of each component to their exact
locations, obtaining bins $I_i$ of widths $w_i$. Keep the old sample
values. Let $J_0$ use step values $\ell_i^0,K^0_{ij}$ on these bins,
and let $R$ have step kernel $(BB^{\mathsf T})_{ij}$. Testing
\eqref{eq:mat} with $y_i=\int_{I_i}G$ and using
$y_i^2\le w_i\int_{I_i}G^2$, $w_i/w_i^0\le1+10^{-9}$ and
$\ell_i^0\le3$ gives
\[
 J_0+R\succeq (0.15-10^{-8}) I.
\]

Here are the row estimates needed for the step error. For a single
output form on one polygon, both endpoints of a fibre have Lipschitz
constant at most $p_{ij}=2$ if $i$ is an axis and $j$ a diagonal, and
$p_{ij}=1$ otherwise. This follows directly from the determinant
ratios in Section~\ref{sec:eq}. Changing the polygon endpoints
contributes at most $2\tau$ per fibre endpoint at fixed $t$.
For $t$ in a true bin the distance to the proxy midpoint is at most
$\Delta/2+\tau$. Each cut in the $u$ variable therefore moves by at most
$p_{ij}(\Delta/2+\tau)+2\tau$, and sampling the input by midpoints
adds at most $\Delta/2+\tau$ at that cut. The disagreement is bounded
by the sum for the two cuts, also for empty or point fibres, since
each inequality describes a half-interval. Thus the integrated
absolute error for the term is at most
\[
 ((1+p_{ij})\Delta+10\tau)/|[i,j]|.
\]
The multiplier error per output form and polygon is at most
$\Delta+6\tau$. For one axis form this gives a combined coefficient
of $1+2+3+3=9$ per polygon. For a diagonal form it gives
$1+2+2+1=6$. The row totals in order are at most $18,18,6,18$
times $\Delta$, plus $120\tau$. The kernel difference is symmetric.
Applying $2|G(t)G(u)|\le G(t)^2+G(u)^2$ before taking the row supremum
bounds $\norm{J-J_0}_{2\to2}$ by $18\Delta+120\tau$. Also
$\ell\ge0.19-3(\Delta+6\tau)>0.17$.

It follows that $J+R\succeq0.07I$. Since $R$ has rank at most four
and $N$ is four-dimensional with $JN=0$, $R$ maps $N$ injectively
onto its range. For $G\perp N$, choose $U\in N$ with $R(G+U)=0$.
Then
\[
 \langle JG,G\rangle=\langle(J+R)(G+U),G+U\rangle
 \ge0.07\norm{G+U}_2^2\ge0.07\norm{G}_2^2 .
\]
This proves Lemma~\ref{lem:inverse}.

\section{Positivity and the residual}\label{sec:field}

The file \texttt{witness.txt} consists of $65557$ integers in the
component order $X,Y,-,+$. Divide by $W=10^{10}$ and interpolate
linearly on the proxy mesh described below. Extend each component by
its nearest endpoint when required. Write $F$ for this field and
$J_{\rm p}$ for the operator in the proxy geometry.

\textbf{Mesh.} For each proxy polygon, intersect each pair of
nonparallel supporting lines of the defining strips. Include the
projections of all these intersections on the applicable output forms
that lie in the component, together with the component endpoints.
Subdivide every resulting gap of length $d$ into $\lceil16384d\rceil$
parts, rounding internal points down to multiples of $1/S$.
All the original breakpoints are exact multiples of $1/S$ by the
parity of the proxy endpoints. Every change of active affine cut
or fibre disappearance is included. The verifier \texttt{field.py}
checks the following bounds in integer arithmetic:
\begin{align*}
 \max\text{ mesh width}&\le 1/16000,& \norm{F}_\infty&\le4,\\
 (\operatorname{Lip} F_X,\operatorname{Lip} F_Y,
 \operatorname{Lip} F_-,\operatorname{Lip} F_+)&\le(7,50,4,4),&
 \max_{\rm knots}|J_{\rm p}F-1|&\le2\cdot10^{-8}.
\end{align*}
For the knot check, if the current segment starts at $x/S$ and ends
at $y/S$ with integer ordinates $f,g$, its partial integral to
$(2x+u)/(2S)$, multiplied by $8SW$, is
\[
 4uf+(g-f)u^2/(y-x).
\]
Completed segments give integers. Floor each primitive independently,
use scale $16SW$ for the equation, and allow $36$ units for at most
nine differences of primitives with factors at most two.
The computed bound at knots was $2229969152296756/(16SW)$.

\textbf{Between knots.} On each gap the multiplier is affine and
each nonempty fibre ends at affine cuts. The primitive of a Lipschitz
field has Lipschitz derivative, so no extra mesh at the input knots
is needed. For one output form on one polygon the derivative of
$J_{\rm p}F$ has Lipschitz constant at most
\[
 4L_i+\sum_{j\ne i}2p_{ij}^2L_j/|[i,j]|,
 \qquad (L_X,L_Y,L_D,L_P)=(7,50,4,4).
\]
The first term bounds the second derivative of the product of the
length and the output field. This gives $192,278,134,134$ respectively.
After summing the applicable polygons and forms the maximum is
$556$. The linear interpolation error is at most
$556/(8\cdot16000^2)$, by comparison with a parabola.

For a true argument $t$, clip it to the proxy component to get
$t_0$ with $|t-t_0|\le\tau$. The field at $t$ equals that at $t_0$.
Each fibre cut changes by at most $4\tau$. Each of at most nine
integrals and three length terms changes by at most $8\tau\cdot4$.
Therefore
\[
 \norm{JF-\one}_\infty
 \le2\cdot10^{-8}+556/(8\cdot16000^2)+384\tau<3\cdot10^{-7}.
\]

\textbf{Positivity.} Partition the unit square into squares of side
$1/1024$. Keep a square separately for each sign of $D$ if its ranges
of $D,P$ meet the proxy intervals enlarged by $10/S$ at both ends.
This covers $\Omega$. Evaluate the four clamped components at the
lower left corner, using the chosen sign for $D$ and the positive
component for $P$. After flooring each value in units of $1/W$ the
smallest sum was $2480968498/W$. The Lipschitz loss for the whole
square is at most $(7+50+4+2\cdot4)/1024$. Hence $T^*F>0.18$ on
$\Omega$. Lemma~\ref{lem:inverse} changes this density by less than
$2720\cdot3\cdot10^{-7}<0.001$ almost everywhere. The corrected density
is positive, has exactly the required marginals and integrates to one.
This proves Lemma~\ref{lem:couple}.

\section{Sampling and integral selection}\label{sec:sample}

Dilate $\nu$ by $m=n-11$, multiply mass by $m$, and translate by $(4,4)$.
The projected density bounds are unchanged. Convolve with the four
uniform segment laws on $[-1/2,1/2]v$ for
\[
 v=(2,0),(0,2),(1,1),(1,-1)
\]
and with a smooth probability density supported in the unit disk.
Call the result $H$. At each lattice site $q$ of the prescribed
colour put weight $2H(q)$. The two diagonal segments together give
normalized area on a fundamental parallelogram of the even-sum lattice.
Tiling by either coset gives total weight $m\alpha$.
For a line reserve its own segment law until last. Its translates
tile that line, so the sum equals twice the arclength integral of
the preceding density divided by $\norm{v}_2$. This is at most two
on an axis line. On a diagonal the arclength integral is $\sqrt2$
times the signed projection density, again giving at most two after
weighting. Average the resulting weights with their translate by
$(2,0)$ to obtain the unit cap by the row inequality. The margins
keep all sites in the board. This proves the fractional lower bound.

For integral selection, enlarge the smoothing radius to $\sqrt n$
by scaling a fixed smooth compactly supported kernel, decrease $m$
by $2\lceil\sqrt n\rceil$, and shift by an extra $\lceil\sqrt n\rceil$
in each coordinate. A disk of this radius contains mass at most
$4\sqrt n$ by one coordinate projection. The smoothing density is
$O(1/n)$, so each site has weight $o(1)$. The total remains
$\alpha n-o(n)$.

Create one vertex for each site and two slot vertices per constrained
line. Each site gives $2^4$ edges, each using the site and one slot
per incident direction. Divide its mass equally among those edges.
This is a fractional matching. The weighted codegree of distinct
vertices is $o(1)$, as a pair specifies at most one site. Kahn's
bounded-rank matching theorem \cite[Theorem 1.5]{kahn}, with unit costs and diverging total mass, gives an integral matching of
size at least $(1-o(1))$ times the fractional mass. Its sites prove
the second assertion of Theorem~\ref{thm:main}. The bounded-rank
hypothesis is crucial to this deduction.

\section{Imposing every slope on the fractional problem}\label{sec:all}

Let $L_{\rm all}$ be the fractional optimum with the same line caps
in all directions and unit site caps. For a fixed family $\mathcal S$
containing the four basic directions, let $M_{\mathcal S}$ be the
corresponding integral optimum. We use primitive integer normals up to
sign. Define $q_{AB}=1$ if $A,B$ are both odd and $q_{AB}=2$ otherwise.
A line with normal $(A,B)$ has lattice step $q_{AB}(-B,A)$ on a
fixed colour.

\begin{theorem}\label{thm:all}
For either colour,
\[
 L_{\rm all}(n,\epsilon)=\alpha n+O(1),\qquad
 M_{\mathcal S}(n,\epsilon)=\alpha n+o(n)
 \quad\text{for every fixed finite }\mathcal S.
\]
\end{theorem}
The two quantifiers in this result are different. The integer error
may depend on the family. A second witness, in the directory
\texttt{all/}, supplies the following stronger form of the coupling.

\begin{lemma}\label{lem:all}
The outer density in Lemma~\ref{lem:couple} can be chosen bounded
by six, with the unfolded measure satisfying
\[
 \left\|\frac{d(A\xi+B\eta)_\#\nu}{dt}\right\|_\infty\le q_{AB}
\]
for every primitive normal. Here the subscript $\#$ denotes pushforward.
\end{lemma}

\subsection{A correction by strips}

In this subsection all filenames refer to \texttt{all/}. Write
$U=2X+Y$, $V=2X-Y$, $W'=-X+2Y$ and $I=[0.956,1.428)$.
Split $I$ at $1.113$ and $1.271$. Define $100P_0$ by adding the
entries of the following table when the specified form is in the
corresponding subinterval, using zero outside.
\[
\begin{array}{c|rrr}
 & I_1&I_2&I_3\\\hline
 U&50&50&64\\
 V&139&137&150\\
 W'&86&150&149
\end{array}
\]
Add to $100P_0$ the four terms
\begin{align*}
 &-150\one_{\{U,V\in I\}}
 -29\one_{\{U\in I,\ W'\in[0.280,0.956)\}}\\
 &+78\one_{\{W'\in I,\ U\in[1.428,1.950)\}}
 -44\one_{\{V\in I,\ U\in[1.428,1.950)\}}.
\end{align*}
Seek the density $T^*F-P_0$. Its equation is $JF=\one+TP_0$,
whose right side is orthogonal to $N$. The new witness has $65668$
ordinates with the same two scales as before. Its mesh also includes
all intersections of candidate affine cuts for each strip term on
each fibre, projected to the output and rounded down to a multiple
of $1/S$ before subdivision. In \texttt{geometry.py} these cuts are
computed in units $1/(6S)$, as the possible nonzero divisors for
the free axis coordinate have absolute value at most three.
The residual is checked at the knots by integrating each indicator
as a fibre length times its coefficient. The allowance of $50$ units
at scale $16SW$ includes flooring the extra right side.

The checked proxy knot residual is below $10^{-8}$. Component
magnitudes are at most three and Lipschitz constants are at most
$(12,50,7,8)$. Between knots the second derivative bound for the
left side is at most $4200$ using nine terms, cut slopes at most
two and $|\ell'|\le6$. For the extra right side, each term is
piecewise affine and its fibre length has slopes at most four
in absolute value (free coordinate an axis, strip cut slopes at
most two). For each gap, any unsampled kink lies within $1/S$
of the left endpoint. The sum of absolute coefficients is below
$20$ and there are at most three output form and polygon choices.
So this part has Lipschitz constant at most $240$ and interpolation
error at most $480/S$ by comparison with the affine part after
the last kink. Here the free coordinate for $D,P$ is $X$, so
a cut of $eX+fY$ has slope of magnitude $|f/(e\pm f)|$.

On returning to true parameters, for $TP_0$ each cut moves by at
most $4\tau$ and the resulting error is at most $480\tau$.
Together with the earlier $384\tau$ bound and interpolation,
the true residual is below $3\cdot10^{-6}$. The density correction
from Lemma~\ref{lem:inverse} is less than $0.02$.

The file \texttt{boxcheck.py} recursively quarters the square. Once
the side $d<h_0-10/S$, at most one sign of $D$ occurs. It encloses
each strip form using its corner extrema and enumerates all resulting
strip index combinations, discarding only impossible ones by $V\le U$.
The clamped field sum at the lower left corner is widened by
$(\lfloor94dW\rfloor+6)/W$ before subtracting the interval for $P_0$.
The Lipschitz loss is at most $(12+50+8+16)d$. On all retained
boxes the uncorrected density lies in $[0.025,5.9]$. Thus the
corrected density is positive and at most six almost everywhere.
This proves the coupling part of Lemma~\ref{lem:all}.

\subsection{Certifying all oblique projections}
The four original directions are already handled. By symmetry take
$A>B>0$ and restrict the projection coordinate to $0\le z\le(A+B)/2$.

After unfolding, the spherical part consists of four images of
uniform spherical measure, each of mass $\beta$. Two are centred
at $(1/2,p/2)$ and $(1/2,1-p/2)$ with semiaxes
$\beta\sqrt{15}/4,\beta/4$. The other two interchange the coordinates.
Indeed $z_1+z_2$ and $z_1-z_2$ are orthogonal, and reflection
undoes the absolute value in the latter coordinate. Thus for each
$(j,k)=(A,B),(B,A)$ and $t=p,2-p$ add a constant
$2/\sqrt{15j^2+k^2}$ on the interval of centre $(j+kt)/2$
and radius $\beta\sqrt{15j^2+k^2}/4$.

The eight images of the coupling have disjoint interiors and density
at most $6/w$, by the Jacobian $w^2/2$ and mass $w/2$ per image.
Thus the entire projected density is at most
\[
 \frac{6/w+4+4/\sqrt{15}}{A}<\frac{23.3}{A}.
\]
It remains to check $A<24$ when $q_{AB}=1$ and $A<12$ otherwise.
The file \texttt{oblique.py} tests these $85$ normals by interval
subdivision. The following details specify the upper sums.

Use $a',b'$ obtained by interchanging and independently signing $A,B$.
Set $c'=\max(0,-a')+\max(0,-b')$, $g'=a'+b'$, $k'=a'-b'$. The
line equation is
\[
 g'X+k'Y=\frac{2(z-c')-pg'}{w}.
\]
Solve for the coordinate with larger absolute coefficient, writing
it as $(t-Ks)/G$ with $G=A+B$, where $s$ is the other coordinate.
Here $t$ is the right-hand side multiplied by the sign of the
larger coefficient and $K$ is the remaining signed coefficient
after the same multiplication. The mass $w/2$ per image gives
$G^{-1}\int f\,ds$ for each polygon on its clipped interval.

For an interval of $z$, enclose $t$ by evaluating the endpoints.
Each cut becomes $l\le (et+ds)/G\le u$. Using the two extreme
values of $et$ gives an outer interval containing every allowed
$s$ and an inner interval contained in every fibre. For $d=0$
keep the inner interval only if the entire range lies strictly
inside the cut. An outer length times $6/G$ suffices as a first
bound. For a sharper bound use
\[
 f\le\sum_{i=1}^4(F_i+0.1)-0.38-P_0,
\]
where the four fields are evaluated on $X,Y,D,P$ respectively.
All shifted fields are nonnegative, as checked on their knots.
For each field enclose its argument over the outer interval and
the $t$ range. Integrate the shifted field over that enclosure,
intersected with $[0,1]$ for the axes, $[-1,0]$ for negative $D$
and $[0,2]$ for the other diagonal cases. Divide by $|d|$,
which is nonzero for all four forms. This includes the factor $1/G$.
Subtract $0.38$ times the inner length divided by $G$.
For $P_0$ the routine \texttt{subterms} gives a sum of nonnegative
strip terms. Equality is checked on every cell of the common
partition of $[-4,4)^3$ in the three form values. Subtract the
corresponding inner lengths times their coefficients divided by $G$.

Coordinates are rounded outwards in units of $10^{-6}$, including
a $10/S$ allowance for domain endpoints. The values used for
$p,w$ are $0.2115883016,0.3307010649$, each accurate to $10^{-10}$.
A further unit of $10^{-6}$ covers the error in $t$ since
$|t|<500$, $G<48$ and $w>0.33$. For the spherical intervals
two units cover the centre error and the radius is rounded up
using $\beta<0.063505$. Integer square roots give upper bounds on
the constant heights in units of $10^{-9}$.
For the primitives, sum the left endpoint values with one unit
of $10^{-10}$ for rounding and the appropriate slope bound times
$10^{-6}$ added on every cell. Divide positive contributions
rounding up and subtractions rounding down in units of $10^{-9}$.
These vector operations fit signed 64-bit integers. In particular
the numerator for $t$ is bounded by $2\cdot10^{18}$,
the interpolation products by
$50\cdot10^{10}\cdot10^{12}/16000^2$, and each primitive sum by
$2\cdot10^6\cdot4\cdot10^{10}$. All other coordinate cut products
use coefficients below $150$ and intermediate coordinates of
magnitude below $10^{12}$ in grid units. The spherical square roots
use arbitrary-precision integers. The run certifies the required
bounds with slack at least $0.001$ on $1759$ intervals.

All corrected density bounds hold almost everywhere. Fubini's theorem
passes them to almost every parallel fibre for each direction, and
smoothing gives continuous projected densities bounded at every
offset. This completes the proof of Lemma~\ref{lem:all}.

\subsection{Transferring the stronger witness}

For a finite family, add one uniform segment law in each additional
lattice step $q_{AB}(-B,A)$ before sampling. The margins grow by
a fixed constant, and the line sum is bounded by $2/q_{AB}$ times
the projected density. The same matching proof now gives the integral
conclusion of Theorem~\ref{thm:all}.

For the all-line fractional conclusion insert segments for the four
basic directions and all symmetry images of the 85 exceptional
normals. We need uniform control over the other directions without
enlarging this fixed list. Dilate by $m=n-O(1)$ and multiply mass
by $m$, with sufficient margin for these convolutions and the site
average. The outer density is at most $6/(mw)$. On any translate
of a sampled line, at most $1+m/(q_{AB}A)$ sites meet the square,
taking $A>B>0$ by symmetry. Thus the outer weighted sum after any of
these convolutions is at most
\[
 12/(mw)+12/(wq_{AB}A).
\]

Before smoothing, truncate each of the four dilated middle densities
at the fixed height $\lambda=10^{-4}$. Each is an affine image of
the planar projection of spherical area, hence in coordinates of
its ellipse has density $(c_0/m)(1-|z|^2)^{-1/2}$ for $|z|<1$,
zero outside, with $c_0$ fixed. This follows by projecting the
upper and lower graphs of the sphere. The discarded part is contained
in $1-|z|^2\le(c_0/(m\lambda))^2$. Integration in polar coordinates,
with area factor proportional to $m^2$, shows that the mass loss is
$O(1)$. Along any chord a truncated component has total variation
at most $4\lambda$, counting boundary jumps. For a compactly
supported function of bounded variation the error in the lattice
sum versus its integral divided by spacing is at most the total
variation, by summing oscillations over step intervals. This estimate
is uniform in the translate and survives convolution. Using
the middle projection bounds, multiplying by the site factor two
and summing over the four middle components gives a total line bound,
including the outer part, of
\[
 \frac{12}{mw}+\frac{2(6/w+4/\sqrt{15}+4)}{q_{AB}A}
     +32\lambda <2
\]
for $q_{AB}A\ge24$ and sufficiently large $n$.
The fixed directions still satisfy their exact caps because
truncation only removed mass. Fundamental-cell tiling preserves
the remaining total, which is $\alpha n-O(1)$. This proves
Theorem~\ref{thm:all}.

\subsection{A bounded replacement for spherical measure}
\label{sec:bounded}

For the boundary argument in Section~\ref{r-sec:reflect} we will need
a bounded continuum density. Keep the eight outer pieces and replace
only the spherical component. Put
\[
 D_R=\{(x,y): |y|\le 1/4,\ |x|+|y|\le1\},\qquad z_1=x+y,\quad z_2=x-y.
\]
On the bottom side use the map $(x,y)\mapsto(1/2+\beta x,p/2+\beta y)$
with mass $\beta$, then use the corresponding maps on the other three
sides. In this subsection $r$ denotes the probability density on $D_R$.
We require $x+y$ and $x-y$ to be uniform on $[-1,1]$ and $y$ uniform
on $[-1/4,1/4]$. The first two conditions restore the two diagonal
marginals, and $v=p+2\beta y$ fills $[e,f]$ at density one.
The $x$ marginal must be bounded by one, so that the two opposite
sides give at most two on the central axial interval. This interval
is disjoint from the outer projections since $1-2\beta>g$.
The following certificate gives $r\le 5/2$ and also verifies the
oblique projections for the combined measure.

Here are reproducible details for the additional finite certificate.
Put $k=8$. In coordinates $(kz_1,kz_2)$ take grid squares with
lower left vertex $(i,j)$, $-k\le i,j<k$. Split by the increasing
diagonal. List the two triangles in each square by first giving the
bottom left and top right vertices, then the bottom right or the
top left vertex, in that order. Take $i$ increasing in the outer
loop and $j$ increasing in the inner loop. Keep triangles with
$|kz_1-kz_2|\le k/2$ at every vertex, giving 224 triangles.
The three columns of \texttt{middle.txt}, divided by $10^5$, give
the vertex values of $r$ on each triangle. Interpolate affinely
within each triangle. Values on shared edges do not affect the
measure. The checker confirms the stated range and symmetry under
$(z_1,z_2)\mapsto(-z_2,-z_1)$.

To project onto $a x+b y$, evaluate $T=2k(a x+b y)$ at the three
vertices. Write $l\le u\le v$ for the results and $r_l,r_u,r_v$ for
the corresponding values. For $t$ in a nonempty interval $(l,u)$
put $H=(t-l)/(u-l)$ and $J=(1-H)r_l+Hr_u$. In $(u,v)$ instead put
$H=(v-t)/(v-u)$ and $J=(1-H)r_v+Hr_u$. At projection coordinate
$t/(2k)$ the contribution is
\[
 \frac{H}{2k(v-l)}
 \left(J+r_l+(r_v-r_l)\frac{t-l}{v-l}\right).
\]
Indeed the triangle area in $(x,y)$ is $1/(4k^2)$, the uniform
probability projection is triangular with height $4k/(v-l)$, and
the mean along a section is the average of its endpoint values.
For the three exact marginals test the two one-sided endpoints
and midpoint of each interval between consecutive projected
vertices. These determine each quadratic exactly. For the $x$
marginal bound all three quadratic Bernstein coefficients by one.
These checks give the four basic projection caps by the preceding
unfolding argument.

For $A>B>0$ the four middle projections are now bounded in sum by
$5(5/2)/A$, using the widths $1/2$ and $2$ of $D_R$ for each
of two orientations. Since $6/w+12.5<34$, check only $q_{AB}A<34$.
The program \texttt{bounded.py} performs this test for 171 normals,
using the same eight outer images and subdivision as in
Section~\ref{sec:all}. In that computation the updated bounds
$A+B<68$, $|t|<500$ still allow the stated rounding guard, with
intercept numerator below $3\cdot10^{18}$.

For $(a,b)=(A,B),(B,A)$ the two physical centres project to
$C=(a+bp')/2$ with $p'=p$ or $2-p$. Use
$t=\pm2k(z-C)/\beta$ in the triangle test, with minus for the
reflected centre, using symmetry in $x$. Discard intervals outside
$|z-C|\le\beta\max\{a,(3a+b)/4\}$, the support bound from $D_R$.
Use $p=0.2115883016$ and $\beta=0.0635047844$ to within $10^{-10}$.
The support comparison in units of $10^{-10}$ for twice or four
times the offset has guard 500. Round the $t$ interval out in
units $10^{-5}$ and enlarge by two further units at each end.
These guards suffice since $a,b\le33$, $2k=16$ and $\beta>0.0635$.
On each of the two clipped ranges take upper endpoint bounds on
each of the three affine nonnegative quantities $H,J$ and the
long-edge value separately, rounding up in units $10^{-5}$.
Use the larger of the two resulting contributions for the triangle,
rounding up in units $10^{-9}$. Scaled centre differences before
division have magnitude below $2\cdot10^{12}$, multiplied by at
most $8\cdot10^5$. Edge interpolation products are below
$10^{15}$, all within signed 64-bit range. The check succeeds on
4341 intervals with slack at least $0.001$.

Finally dilate and convolve as in Section~\ref{sec:all}, using
segments for all normals with $q_{AB}A<80$ and the basic directions.
The density before smoothing is bounded by $(5/2)/(\beta m)$
because the components have disjoint interiors. Thus the sampled
weights are at most $5/(\beta m)<79/n$ for $m=n-O(1)$ and large
$n$. Any remaining primitive line sees at most $1+m/(q_{AB}A)$
sites on each translate of the support square. The resulting bound
on its weight is less than two for large $n$. Tiling proves the
claimed total.

\section{Four basic directions and their weights}\label{r-sec:rigidity}
Site coordinates are $((i+1/2)/n,(j+1/2)/n)$ for
$0\le i,j<n$, with one fixed parity of $i+j$. A basic line is a row,
column or diagonal of slope $1$ or $-1$. We allow weight at most two
on each. The weights below are based on the continuum dual in
\cite{pre}, with the same normalization for both colours
as in the work of \cite{aps}. We spell out the formulas
so that the integer obstruction can be checked independently.

We retain the constants $r,h,a,b,w,p,\beta,c,d,e,f,g$ from
Section~\ref{sec:fold}.
By reflecting in the midlines
and interchanging coordinates, fold a point to $(u/2,v/2)$ with
$0\le v\le u\le1$. Write
\[
 s=(u+v)/2,\qquad t=1-(u-v)/2,
 \qquad u=1+s-t,\quad v=s+t-1 .
\]
The two axial projection arguments $u,v$ are, in some order,
$2\min(\xi,1-\xi)$ and $2\min(\eta,1-\eta)$ at a site $(\xi,\eta)$.
The diagonal arguments $s,t$ are the two values $1-|\xi+\eta-1|$
and $1-|\xi-\eta|$ in increasing order.

Define
\[
 \lambda=\frac{2w^2-\beta^2/8-(g-p)^2/2}{p-\beta},\quad
 C_0=\lambda(g-p)-(g-p)^2/2,\quad
 K=\frac1{\lambda(1-p)+2C_0}.
\]
Write $L=2w-\lambda$ and $g'=2(p+\lambda)-g$. The isolating
interval for the cubic above gives
\[
\begin{gathered}
 1.25<K<1.26,\qquad 0.583<\lambda<0.585,\\
 0.077<L<0.078,\quad 0.866<g'<0.867,\quad 0.512<g-p<0.514 .
\end{gathered}
\]
Use the dimensionless polynomials
\begin{align*}
 A_1(x)&=2\lambda(x-p)-(x-p)^2,\qquad
 A_L(x)=\lambda(x+w-p)-w^2,\\
 A_2(x)&=A_L(d)+2w(x-d)-(x-d)^2,\\
 B_Q(x)&=(x-g)(x-g')/2,\qquad
 B_L(x)=C_0+\beta^2/8-\lambda(x-p).
\end{align*}
Take $A$ to equal $0,A_1,A_L,A_2$ on the consecutive intervals cut
by $p,c,d$, and $B$ to equal $B_Q,B_L,B_Q,0$ on the intervals cut by
$e,f,g$. These functions are continuous, nonnegative and strictly
positive on $(p,1]$ and $[0,g)$ respectively. In the following identity
$G$ is the slack including the scale $K$:
\[
 G=K(A(s)+A(t)+B(u)+B(v))-1.
\]
Expansion using $c=p+w$, $d=1-w$, $1-p=2(w+\beta)$ gives
\begin{align*}
 A_1(s)+A_2(t)+B_Q(u)+B_Q(v)&=1/K,\\
 A_L(s)+A_L(t)+B_L(v)&=1/K .
\end{align*}
The total continuous cost at capacity two is
$4K\int_0^1(A+B)=\alpha$ by piecewise integration.
The identities and the cost can all be verified by reduction
modulo the cubic of $r$. In particular these computations do not
assume an optimal primal measure.

\section{The count in four corner squares}\label{r-sec:round}
For a set satisfying the four basic line caps define
\[
 N=|S|,\qquad J=\#\{z\in S:u(z)\le4/5\}.
\]
Thus $J$ counts sites in four corner squares of side $2/5$.
Put
\[
 k=41/1000,\quad D=p-\beta,\qquad
 C_R=1+2c-4p+g,\quad C_Q=C_R-D=1-3p+2g .
\]
In particular $D>0$. The isolating interval gives
$1.255<K<1.256$, $0.58395<\lambda<0.58397$,
$L>0.0774$, $0.0635<\beta<0.06351$ and $g'>0.8661$.

\begin{theorem}\label{r-th:arithmetic}
For either colour, writing $\Delta=\alpha n-N$, we have
\begin{equation}\label{r-eq:round}
 \Delta+\frac{1.68}{n}\ \ge\
 k\left| C_R\Delta+D(J-4wn)\right|.
\end{equation}
This also holds for nonnegative weights with $N,J$ the corresponding masses.
\end{theorem}

\begin{proof}
Set
\[
 F(x)=2(x-p)_+-(x-c)_+-(x-d)_+,\qquad H(x)=(g-x)_+.
\]
Write $Z=F(s)+F(t)+H(u)+H(v)$. We prove
\begin{equation}\label{r-eq:point}
 G\ge k |Z-C_i|,\qquad
 i=Q\text{ if }u\le4/5,\quad i=R\text{ otherwise}.
\end{equation}
The functions $KA\pm kF$ and $KB\pm kH$ then give two systems of
nonnegative line weights. Indeed $A$ is nondecreasing,
$A(x)/(x-p)\ge2\lambda-w$ for $p<x\le c$, and $F\le1-p$.
Also $B(x)\ge(g'-g)H(x)/2$ by convexity and the left slope at $g$.

For $u\le4/5$, use reference values $2(s-p),1-p$ for $F(s),F(t)$
and $g-x$ for $H(x)$. They sum to $C_Q$. For $x\le4/5$ we have
\[
 B(x)-B_Q(x)\ge\tfrac12(g'-4/5)(x-g)_+,
\]
using $(x-e)(f-x)/2$ for the difference on $[e,f]$. Also
\begin{align*}
 A(s)-A_1(s)&\ge L|F(s)-2(s-p)|,\\
 A(t)-A_2(t)&\ge L|F(t)-(1-p)|.
\end{align*}
Indeed $t\ge1/2>p$. Across $c,d$ the outer quadratic and the
middle affine function diverge at initial speed $L$, then faster.
Past both breaks the speed is $2(1-p-\lambda)>2L$, whereas
the errors on the right grow at speed at most two before multiplication
by $L$. Below $p$, $-A_1(s)\ge2\lambda(p-s)$. Thus the first
polynomial identity for $G$ proves \eqref{r-eq:point}.

For $u>4/5$ we have $s>0.4$. Put $m=|v-p|$, $z=1-u\le0.2$,
$l=2\beta$. In decreasing order the distances of $s,t$ to $[c,d]$ are
\[
 a_1=(m+z-l)_+/2,\qquad a_2=(|m-z|-l)_+/2 .
\]
Now $Z-C_R=-a_1-a_2+(v-g)_+$ is nonpositive as
$a_1+a_2\ge v+1-2d\ge v-g$. The second identity gives
\[
 G/K=\sum_{i=1}^2 a_i(L-a_i)+B(v)-B_L(v).
\]
As $L-k/K>h_*=0.0445$, it suffices to prove
$B(v)-B_L(v)\ge \sum_i a_i(a_i-h_*)$. For $v\le g$ the left
side is $(m^2-\beta^2/4)_+/2$.
\begin{enumerate}
\item If $a_2=0$, then $a_1\le\min(m,(m+0.073)/2)$. The case
$m\le h_*$ is immediate. For $h_*\le m\le0.073$ use
$(m^2-0.032^2)/2\ge m(m-h_*)$, by concavity of the difference
and its endpoint values. For $m\ge0.073$ the difference between
$(m^2-0.032^2)/2$ and
$(m+0.073)(m+0.073-2h_*)/4$ is increasing and positive.
\item If $z>m+l$, put $a=z-l\le0.073$. The distances have
sum $a$ and difference $m<a$. It suffices that
$2h_*a\ge a^2+\min(a^2,0.032^2)$, which holds on the two
intervals by checking $0,0.032,0.073$.
\item If $m>z+l$, put $a=m-l$. The sum is $a$ and the difference
is $z$. Use $z^2\le 0.2a$ and $l+h_*>0.1$ to get
$(m^2-0.032^2)/2\ge (a^2+z^2)/2-h_*a$.
\end{enumerate}
For $v>g$ only the last distance pattern is possible. The difference
of the two sides is at least
\[
 (0.512^2-0.032^2)/2+0.58(m-0.514)
 -((m-0.127)^2+0.2^2)/2+h_*(m-0.128)>0.
\]
Use linear continuation at $g$ and check the endpoints $0.512,0.789$
of the enclosing interval for this concave quadratic. This proves
\eqref{r-eq:point}.

The continuum costs are
\[
 4\int_0^1[K(A+B)\pm k(F+H)]
     =\alpha\pm k(C_R\alpha-4wD).
\]
This follows by direct integration, using $c+d=1+p$ and
$4(w+\beta)=\alpha$ for the linear terms.
The price on an axial projection, $(KB\pm kH)(2\min(x,1-x))$,
is convex. The derivative jumps of $B$ at $e,f$ are $\beta/2$
and the jump at $g$ remains positive after perturbation.
On a centred diagonal coordinate $x$, the function
\[
          (KA\pm kF)(1-|x|)+Kx^2
\]
is convex. The derivative jumps at $c,d$ in the argument of $A$
are at least $KL-k>0$ after perturbation, and the uncorrected
slope at argument one is zero. The midpoint sum cannot overestimate
the integral on axial cells. On a diagonal cell of width $2/n$
its excess is at most $K(2/n)^3/12$ by integrating the quadratic.
There are at most $n$ such cells per diagonal family.
The cells within each projection have disjoint interiors inside
its full range, and any uncovered price is nonnegative. With
capacity two, multiplying normalized costs by $n$ gives an error
at most $4K/(3n)$. Thus
\[
 N\pm k(C_R N-DJ)
 \le n[\alpha\pm k(C_R\alpha-4wD)]+1.68/n .
\]
This is \eqref{r-eq:round}.
\end{proof}

\subsection{An exact parity law at small deficit}
\label{r-sec:highparity}

In this subsection $J$ is reused for a line statistic and $D(x)$ for a clipped function. Write the previous corner count as $N_Q=\#\{u\le 0.8\}$ and
$N_H=\#\{u\le 0.8,\ v\le p\}$, with the folded coordinates of
Section~\ref{r-sec:rigidity}. Thus the high part of the corners is
identified by an actual coordinate cut. For $N$ monochromatic sites
satisfying the four basic line caps, we have
\begin{equation}\label{r-eq:highparity}
 \left|2N_H-N_Q+5N-8n\right|
 \le \frac{8}{K\beta^2}\left(\alpha n-N+\frac{1.68}{n}\right)
         +\frac{16}{\beta n}.
\end{equation}
In particular if
\[
 \alpha n-N< K\beta^2/8-1.84/n ,
\]
then $2N_H-N_Q+5N=8n$ exactly. In this window $N-N_Q$ must be
even. The limiting threshold $K\beta^2/8$ exceeds $0.000632$.

\begin{proof}
For $b>0$ let $[x]_b=\min(b,\max(0,x))$ and put
\[
 P(x)=[f-x]_\beta,\quad D(x)=[x-c]_{2\beta},\qquad
 J=P(u)+P(v)+D(s)+D(t).
\]
The pointwise estimate we need is
\begin{equation}\label{r-eq:paritypoint}
 \left|J-\frac\beta2
   \big(5-\one_{\{u\le0.8\}}+2\one_{\{u\le0.8,\ v\le p\}}\big)
 \right|\le \frac4\beta\,G/K .
\end{equation}
The verification below uses
$0.0635<\beta<0.0636$, $L=2w-\lambda>0.077$.

First let $u\le0.8$. Use the first dual identity, in which all
four excesses are nonnegative. The bounds
$D(s)\le (s-c)_+$ and $2\beta-D(t)\le (d-t)_+$
are paid for by the excesses over $A_1(s),A_2(t)$ with factor $1/L$.
On $[e,f]$ the excess $B-B_Q=(x-e)(f-x)/2$ gives
\[
 |P(v)-\beta\one_{\{v\le p\}}|\le 4(B(v)-B_Q(v))/\beta ,
\]
also valid off that interval. For $P(u)$ use the same estimate
when $u\ge p$ and use
$P(u)\le4(B(u)-B_Q(u))/\beta+2(p-u)$ when $u<p$,
by expansion on $[e,p]$ and $2(p-u)\ge\beta$ below $e$.
Here $s\le u$, so $2(p-u)$ is covered by
$4(A(s)-A_1(s))/\beta$ in the case $D(s)=0$.
This proves \eqref{r-eq:paritypoint} in the corners.

For $u>0.8$ we may assume $v\le g$. In fact at fixed $u$
and $v\ge g$ the value $J=4\beta$ is constant while $G$
is nondecreasing in $v$. Write
\[
 M=|v-p|,\qquad h=1-u,\qquad
 a=(M+h-2\beta)_+/2,\quad b=(|M-h|-2\beta)_+/2,
 \quad z=(M-\beta/2)_+ .
\]
Here $a,b$ are the two distances of $s,t$ from $[c,d]$ in
decreasing order. The second dual identity gives
\[
 G/K=a(L-a)+b(L-b)+z(z+\beta)/2 .
\]
Indeed $s,t>p$, and $B(v)-B_L(v)=(M^2-\beta^2/4)_+/2$.
Clipping the linear functions in $J$ gives
$|J-5\beta/2|=|a+\operatorname{sgn}(M-h)b-z|$.
We show that the right side multiplied by $\beta/4$ is at most $G/K$.

If $h>M+2\beta$, put $x=h-2\beta\le0.073$ and
$y=\min(M,\beta/2)$. The discrepancy is $y\le x$, and
$G/K=Lx-(x^2+y^2)/2\ge y(L-0.073/2-0.032/2)$.
If $M>h+2\beta$, put $x=M-2\beta\ge h$.
The discrepancy is $3\beta/2$, and
\[
 G/K=(L+2\beta)x-h^2/2+15\beta^2/8\ge15\beta^2/8
\]
since $h\le0.2$. In the remaining case $b=0$ it suffices
to show $G/K\ge0.016(a+z)$. The difference is bounded below by
\[
 0.061 a-a^2+z(z+0.031)/2 .
\]
This is nonnegative for $a\le0.061$. If $0.061<a\le0.073$,
use $z\ge a-0.032$ since $M\ge a$. The bound becomes
$0.0445a-a^2/2+0.000016>0$.
For $a>0.073$ use $z\ge 2a-0.105$ since $h\le0.2$.
The bound becomes $a^2-0.118a+0.003885>0$.
This finishes the pointwise proof.

The sum of the $J$ line weights at full capacity is
$4n\int_0^1(P+D)+E=4\beta n+E$ with $|E|\le8/n$.
Indeed the total variations of the derivatives of
$P(1-2|z|)$ and $D(1-|z|)$ are $8$ and $4$ respectively,
and the midpoint error is at most the square of the spacing
times this variation divided by eight. The two axial families
have spacing $1/n$ and normalization factor two, and the two
diagonal families have spacing $2/n$. Omitted diagonal endpoints
have zero $D$ weight for $n\ge 2$. The integral follows by
$\int P=\beta p$ and $\int D=2\beta(w+\beta)$.
Each missing slot costs at most $4/(K\beta)$ times its original
dual weight, since $P\le4B/\beta$ and $D\le4A/\beta$
by monotonicity and evaluation at $f,c$, respectively.
Summing \eqref{r-eq:paritypoint} and the missing-slot bounds
charges the same dual deficit only once. The original dual cost
is at most $\alpha n+1.68/n$, since $B(1-2|z|)$ is convex
and $A(1-|z|)+z^2$ is convex after extending $A$ by zero
to negative arguments. Thus only the at most $2n$ diagonal
intervals have positive midpoint error, each at most
$Kn(2/n)^3/12$. This proves \eqref{r-eq:highparity};
$n=1$ also satisfies it directly. The integrality assertion follows
from $1.68+2K\beta<1.84$ (use $K<1.2557$).
\end{proof}

\section{Eliminating the constant loss at the boundary}\label{r-sec:reflect}\label{r-sec:bounded}

Let $L_{\rm all}(n,\epsilon)$ denote the maximum total nonnegative
weight on one colour with every line of weight at most two and each
site of weight at most one. Let $L_4$ impose just the four basic line
caps. The lower estimate uses the bounded continuum certificate from
Section~\ref{sec:bounded}. The upper bound, the arithmetic inequality
and its conclusions for integer sets are independent of that certificate.

\begin{theorem}\label{r-th:reflect}
For either colour,
\[
 \alpha n-O(1/n)\le L_{\rm all}(n,\epsilon)
   \le L_4(n,\epsilon)\le\alpha n+1.68/n.
\]
The lower bound permits a site cap of $79/n$ for large $n$.
\end{theorem}

\paragraph{Input from the bounded packing.}
Sections~\ref{sec:eq}--\ref{sec:all} and~\ref{sec:bounded} give a
density $f$ on the unit square with the following properties.
Extend $f$ by zero. Its mass is $\alpha$. Its density projected
under $(x,y)\mapsto Ax+By$ for any primitive normal is at most
$q_{AB}$, where $q_{AB}=1$ for two odd coordinates and $q_{AB}=2$
otherwise. For nonbasic normals of height $h=\max(|A|,|B|)$
with $q_{AB}h<34$, there is fixed positive slack.
This is the 171-normal check for the triangular middle component
in Section~\ref{sec:bounded}. The density is bounded by $5/(2\beta)$ up to null sets,
and by $6/w$ in a neighbourhood of the boundary.
It vanishes near the four vertices. Each axial marginal is two
in an inner neighbourhood of each endpoint. For $q_{AB}h\ge34$
one has the projection bound $(6/w+12.5)/h$ by the widths of
the middle regions and the bound on the outer density, as in Section~\ref{sec:bounded}.
Thus all nonbasic directions have strict slack.

Here we also need a representative with uniformly bounded variation
on lines parallel to the axes. Indeed the exact corrected outer field
in Section~\ref{sec:bounded} satisfies $(\ell I+K_{\rm op})U=1+TP_0$ on four intervals. Here $K_{\rm op}$ denotes the integral operator $K$ of Section~\ref{sec:eq}, and $U$ is the corrected field.
The proof of the inverse bound gives $U$ bounded and $\ell\ge0.17$.
Each term of $K_{\rm op} U$ integrates a bounded function between
piecewise affine Lipschitz endpoints, giving zero when they cross.
The terms of $TP_0$ have the same property by the strip formulas.
Thus $U$ has a piecewise Lipschitz representative with finitely many
pieces. Its four pullbacks, the polygon restrictions, the strip
correction and the piecewise affine middle density all have the
required variation bound. It suffices to work with essential
variation on almost every parallel slice.

\begin{proof}[Proof of Theorem~\ref{r-th:reflect}]
The upper bound follows from \eqref{r-eq:round}. For the lower bound
use the full square $[0,n]^2$ with density
$f_n(x,y)=f(x/n,y/n)/n$. Convolve with a smooth even probability
kernel in the unit disk and with the uniform probability measures
on centred segments of vectors $q_{AB}(-B,A)$, one for every
primitive normal up to sign with $q_{AB}h<80$. Write $H_n$ for
the result. The combined kernel has fixed compact support and
is centrally symmetric. The diameter may be large but is independent
of $n$. Initially give each site of the entire translated parity
lattice $(i+1/2,j+1/2)$, $i+j\equiv\epsilon\bmod2$, mass $2H_n$.

The two unit diagonal steps span a fundamental parallelogram of
area two. Its translates tile the plane, so the total is exactly
$\alpha n$. Reserving the segment parallel to a given tested line
until last shows that the sum on that line is $2/q_{AB}$ times
the projected density before this last convolution, evaluated at
its offset. Indeed the corresponding translates tile the line and
arclength is divided by $q_{AB}\sqrt{A^2+B^2}$. The projection caps
hold everywhere after smoothing. Nonbasic tested lines have uniform
positive slack.

We fold the external sites back without shrinking the square.
At the left edge send $(-a,y)$ to $(a,y+1)$ for each positive
half-integer $a$. At the right edge reflect across $x=n$ and add
one to $y$. Apply the transposed rule at the horizontal edges.
For all large $n$ these operations have disjoint active strips and
all targets are inside, since $f$ vanishes near the four vertices.
The displacement has even coordinate sum. Mass is preserved.

Consider an exterior column and its inner partner. Their combined
mass is exactly two. In fact the initial column totals equal the
axial marginal convolved with a symmetric probability kernel, by
the reserved-segment calculation. Near the left edge that marginal
before smoothing is the step $2\mathbf1_{\{x>0\}}$, up to a null
set. Hence the two values at opposite offsets sum to two, and
similarly at the other edges. The folded sites have individual
mass at most $\max(5/\beta,24/w)/n<79/n$, since both contributions
in each active strip use the outer component.

It remains to control the other projections. Fix one exterior
column. Its masses as a sequence at spacing two along the column,
extended by zeros, have total variation $O(1/n)$. This follows by
integrating the variation bound for the scaled slices against the
convolution kernel. In each of the three other basic projections
the contribution on its offset progression has just been translated
by a bounded integer number of steps, possibly after reversing the
index convention. The bound follows from the fixed width of the
strip and preservation of the parity class. Thus the sum of absolute
changes on that projection is $O(1/n)$ by telescoping. The same
argument applies to each of the bounded number of exterior rows
and columns. For the column projection first pair the columns and then bound
the changes from the exterior rows. For the row projection use
the reversed argument. For diagonals all moves use the translated
sequence estimate. Consequently the sum of positive excesses above two
over all basic lines is $O(1/n)$.

Every nonbasic tested line meets each active column or row in
at most one point, so the $O(1/n)$ perturbation fits inside its
fixed slack. For $q_{AB}h\ge80$ the folded line sum is at most
$(79/n)(1+n/80)<2$ for large $n$. Finally remove mass as needed
from overloaded basic lines. Each removal only decreases other
loads, so this costs $O(1/n)$ in total.
\end{proof}

\section{Why rounding down fails}\label{r-sec:conseq}
Write $\gamma=4w$, $h_0=kD=0.0060714242\ldots$,
$t_0=0.000632$, and put
\[
 b_-=\frac{h_0}{1+kC_R},\qquad b_+=\frac{h_0}{1-kC_R},
 \qquad P(y)=\min\{b_-y,b_+(1-y)\}\quad(0\le y\le1).
\]
In particular $1/b_-+1/b_+=2/h_0$. Let $M(n)$ be the maximum
cardinality over the two colours with only the four basic line caps.
Write $D_{\rm mono}(n)$ for the all-line integer maximum. The
fractional maxima without a colour index are also maxima over
both colours. The lower natural density of an integer set $E$ is
$\liminf_{X\to\infty}|E\cap[1,X]|/X$.

\begin{theorem}\label{r-th:floor}
There is an absolute $c_*>0$ such that, for all sufficiently large $n$,
\[
 D_{\rm mono}(n)\le M(n)\le \alpha n-c_* n^{-1/2}.
\]
More explicitly $M(n)\le\alpha n-P(\{\gamma n\})+1.84/n$.
The set of $n$ with $M(n)\le\lfloor\alpha n\rfloor-1$
has lower natural density at least
\begin{equation}\label{r-eq:density}
             \frac{h_0}{4}+\frac{t_0^2}{2h_0}>0.00155.
\end{equation}
Using the bounded continuum certificate of Section~\ref{sec:bounded}, the same density
bound holds for $M(n)\le\lfloor L_{\rm all}(n)\rfloor-1$.
In particular it also holds with $D_{\rm mono}$ in place of $M$.
Furthermore
\begin{align*}
 \limsup_n(L_{\rm all}(n)-D_{\rm mono}(n))
             &\ge 1+h_0/2>1.00303,\\
 \liminf_{X\to\infty}X^{-1}\sum_{n\le X}
             (L_{\rm all}(n)-D_{\rm mono}(n))
             &\ge 1/2+h_0/4+t_0^2/(2h_0).
\end{align*}
\end{theorem}

\begin{proof}
Equation~\eqref{r-eq:round} puts the integer $J$ in
\begin{equation}\label{r-eq:countinterval}
 [\gamma n-\Delta/b_{-}-1.68/(nh_0),\
   \gamma n+\Delta/b_{+}+1.68/(nh_0)] .
\end{equation}
Rounding to either side of $\gamma n$ gives
$\Delta\ge P(\{\gamma n\})-1.84/n$, since $kC_R<0.081$.

The cubic $12r^3-12r^2-4r+3$ is irreducible over the rationals
by the rational root test. Moreover $1,\alpha,\gamma$ form a basis
of $\mathbb Q(r)$ over $\mathbb Q$. Indeed it suffices to check
$1,p,w$. Multiplying by $r/w$ gives the independent polynomials
$5r^2-2r-1/2$, $r^2-1/2$, $r$ of degree at most two.
Consequently
\begin{equation}\label{r-eq:bad}
 \max\big\{\operatorname{dist}(n\alpha,\mathbb Z),
           \operatorname{dist}(n\gamma,\mathbb Z)\big\}
              \gg n^{-1/2}.
\end{equation}
For completeness let $A,B$ be nearest integers and let $R=\lfloor
\sqrt n\rfloor$. Among $(R+1)^2$ pairs of integers from $[0,R]^2$,
two give equal $iA+jB$ modulo $n$. Subtract them to obtain
$aA+bB=cn$, $(a,b)\ne(0,0)$, $|a|,|b|\le R$, $|c|=O(R)$.
The nonzero field element $a\alpha+b\gamma-c$ has absolute norm at
least a positive constant, by clearing a fixed algebraic denominator.
Its other two conjugates are $O(R)$, so its magnitude is
$\gg R^{-2}$. On the other hand its magnitude is at most $2R/n$
times the left side of \eqref{r-eq:bad}. This proves the claim.
By \eqref{r-eq:round} and \eqref{r-eq:countinterval}, both distances
are $O(\Delta+2/n)$, as $N,J$ are integers. The first assertion
follows. The same argument shows that among $n\le X$ at most
$O(1+X\eta^2)$ sufficiently large indices have
$\alpha n-M(n)\le\eta$, for $0<\eta<1$. Indeed each such index
has both distances $O(\eta)$, and applying \eqref{r-eq:bad} to
the difference of any two shows that they are separated by
$\gg \eta^{-2}$.

For the density conclusion let $t=\{\alpha n\}$ and test the
candidate $N=\lfloor\alpha n\rfloor$. The pair
$(\alpha n,\gamma n)$ modulo two is uniformly distributed on
$[0,2)^2$. Indeed each nonconstant Fourier mode averages to zero by
the geometric series formula and rational independence. Approximation
by trigonometric polynomials gives uniform distribution, in particular
on all the polygonal regions below. Thus $t$ is uniform on $[0,1)$
and, conditionally on the first coordinate, the centre of the
interval \eqref{r-eq:countinterval} is uniform modulo two.

Ignoring the two $O(1/n)$ end corrections, its length is $2t/h_0$.
If $0<t<t_0$ we also require $J\equiv N\bmod2$ by
\eqref{r-eq:highparity}. In this range the proportion of positions
for which no admissible integer lies in the interval is
$1-t/h_0$. For $t_0<t<h_0/2$ use either parity, giving
$1-2t/h_0$. The omitted corrections do not change these areas.
One can first remove a fixed neighbourhood of all boundary segments
and then let its width tend to zero. In either range exclusion of
the candidate bounds $M(n)$ by $N-1$, since subsets remain legal.
The two integrals give
\[
 \int_0^{t_0}(1-t/h_0)\,dt+
 \int_{t_0}^{h_0/2}(1-2t/h_0)\,dt
 =h_0/4+t_0^2/(2h_0).
\]
The numerical inequality follows from $0.14808<D<0.14809$.

Using the bounded packing, Theorem~\ref{r-th:reflect}
gives $L_{\rm all}=\alpha n+O(1/n)$. Hence its floor agrees
with $\lfloor\alpha n\rfloor$ outside a set of density zero.
The excluded regions have positive area arbitrarily close to
$t=h_0/2$ from below. On them $L_{\rm all}-M(n)\ge1+t-O(1/n)$.
This proves the limsup bound. For the mean, use
$\alpha n-M(n)\ge t$ eventually, add one on the excluded regions
and average. This completes the proof.
\end{proof}

The strict inequalities above are additive. Even infinitely many
losses greater than one are compatible with a limit equal to $\alpha$
after division by $n$. The count obstruction singles out a failure of
rounding that the leading constant alone would miss.

\subsection{Checks and limitations}
The program \texttt{verify\_rounding.py} checks the cubic identities
in a rational basis, the numerical bounds and explicit finite instances.
The independent check \texttt{check\_cells.py} divides the triangle
$0\le v\le u\le1$ along every break of the two tests. The 36 cells
give 61 triangles of total area $1/2$. On each triangle each sign
of \eqref{r-eq:point} and \eqref{r-eq:paritypoint} is a quadratic
nonnegativity test. The program checks the three vertices, edge
minima and any strict interior minimum using arithmetic in the cubic
field, for a total of 244 tests. A singular Hessian that attains
an interior minimum attains it on the boundary as well.

For $1\le n\le10^6$, \texttt{scan.py} certifies 1,541 exclusions of
$\lfloor\alpha n\rfloor$, including 32 obtained using the parity
restriction. These are sufficient tests. The counts neither determine
all maxima in this range nor estimate a limiting integer coefficient.

\section{An exact all-line comparison at side 3072}\label{r-sec:3072}

This section uses only finite calculations. It does not require the
bounded continuum construction, or a claim about which slopes
should be active in an optimum.

\begin{theorem}\label{r-th:3072}
For $n=3072$ and either colour,
\[
  L_{\rm all}(n,\epsilon)=L_4(n,\epsilon)
   =\frac{1033336532074}{213322939}
   =4844.00101047\ldots,\quad
  D_{\rm mono}(n)\le M(n)\le 4843.
\]
In particular, the additive loss from the all-line relaxation is
strictly greater than one. No claim of equality in the integer bound
is made.
\end{theorem}

\subsection{A short check of the strict loss}
For the entire section take $n=3072$. Reflection in one midline
exchanges colours, so use $i+j$ even. Rescale the folded arguments
by $n$, writing them as integers $u,v,s,t$. The folded positions are
exactly
\[
 1\le v\le u<n,\quad u,v\text{ odd},\quad
 s=(u+v)/2,\quad t=n-(u-v)/2 .
\]
The orbit preserving colour consists of four points, except for
$t=n$, where it has two. Indeed one can swap the coordinates or
turn the board by a half-turn. Of the reflections of a given
folded site in just one midline, only the required parity is used.

Give every diagonal of label $j$ price $D_j$ and every axis line
of label $i$ price $B_i$. There are two diagonals per $j<n$,
one at $j=n$ and four axis lines per odd $i$. For diagonals the
odd labels occur in one direction and the even labels in the other.
Thus the cost at full capacity and the price paid by a site are
\[
 C=4\sum_{j=1}^{n}D_j-2D_n+8\sum_{i\ {\rm odd}}B_i,\qquad
 D_s+D_t+B_u+B_v.
\]
Here and throughout the sums over odd labels have $1\le i<n$.

The program \texttt{integer3072.py} proposes two sets of nonnegative
integer prices by rounding the perturbed prices of Section~\ref{r-sec:round}
at scale $10^{11}$. It checks all $1\,180\,416$ folded positions,
without trusting the proposal. Write $Q_0$ for the minimum site price
when $5u\le4n$, $R_0$ for the minimum elsewhere. The resulting
integer bounds are
\[
\begin{array}{rrrl}
\toprule
 C&Q_0&R_0&\text{consequence for }N=4844\\
\midrule
 520921494254742&107441700585&108048843006&J\ge4064\\
 447878719039860& 92558299412& 91951156992&J\le4063\\
\bottomrule
\end{array}
\]
Indeed $Q_0J+R_0(N-J)\le C$ in each row. This contradiction,
together with closure under taking subsets, proves the integer bound.

A direct lower witness for the fractional problem is recorded in
\texttt{packing3072.txt}. Its $375\,311$ triples $(s,t,a)$ assign
weight $a/10^{13}$ to \emph{each} site of the orbit, with zero
weight elsewhere. On the full board the integer sums give
\[
\begin{array}{lr}
\toprule
\text{positive sites}&1\,500\,324\\
\text{total weight}&4844.0009861823430\\
\text{maximum site weight}&0.0271196900755\\
\text{maximum basic line weight}&1.9999999899954\\
\text{maximum nonbasic line weight}&1.9926148806785\\
\bottomrule
\end{array}
\]
The program \texttt{direct3072.cpp} reconstructs every even site
individually. For a primitive normal of height $h$ the spacing in
maximum norm is $qh$, with $q=1$ for two odd entries, $q=2$
otherwise. If $qh\ge43$ there are at most $72$ sites and the load
is at most $1.9526176854360$. All $1084$ directions up to sign
with $qh\le42$ are summed directly. A second verifier,
\texttt{verify\_fold.cpp}, uses orbit symmetries and column maxima
instead. The integer price table and this direct lower witness alone
already prove the strict loss. The remaining argument identifies
the exact fractional value.

\subsection{Five marginal lists and a matching dual}

An orbit variable is its total weight divided by four. Each
diagonal label therefore has capacity one except for $n$ with
capacity $1/2$. Each axial label has capacity two. We prescribe
two blocks of orbit variables. A row of a block sums its incident
variables, counting repeated labels with multiplicity. The five
row types and their integer labels are
\[
\begin{array}{clll}
\toprule
\text{block}&\text{row}&\text{range}&\text{labels in a column}\\
\midrule
 Q&S&649,\ldots,1666&s\\
 Q&T&2056,\ldots,3072&t\\
 Q&A&1,\ldots,553\ \text{or}\ 747,\ldots,2227\quad(\text{odd})&u,v\\
 R&H&1666,\ldots,2057&s,t\\
 R&V&553,\ldots,747\quad(\text{odd})&v\\
\bottomrule
\end{array}
\]
For each block use every folded position meeting the listed
conditions. In block $R$, $u>2227$ is left unprescribed.
The two column sets are disjoint. The letters for rows are local
to this section.

Write $Y[P]=\sum_j P(j)Y_j$ for any one marginal list $Y$.
Let $E(j)=(-1)^j$ and write $j$ itself for the identity function.
The eight relations on the target lists are
\begin{align*}
 S[1]&=T[1], & A[1]&=2S[1], & S[E]+T[E]&=0,\\
 A[j]&=2S[j],& A[j^2]&=2S[j^2]+2T[(n-j)^2],\\
 H[1]&=2V[1],& H[E]&=0,& H[j]&=V[n+j].
\end{align*}
Each relation holds on each column by $u+v=2s$, $u-v=2(n-t)$,
$v=s+t-n$ and the opposite parities of $s,t$.

Set each marginal to its full capacity, with the following
exceptions. Let $S_{649},S_{650},A_{2227}$ be free. Split a
single capacity at each of the five shared labels
\[
 (A,V)_{553},\quad (A,V)_{747},\quad
 (S,H)_{1666},\quad (T,H)_{2056},\quad (T,H)_{2057}.
\]
Solving the eight equations for the three free values and the
first share of each split determines positive marginals within
capacity. Rational elimination in \texttt{optimal.py} gives
\[
             4(S[1]+V[1])=\frac{1033336532074}{213322939}.
\]

To bound the optimum from above let $\iota=j\bmod2$. Use the
following prices, dividing all entries by $d_0=3413167024$.
Unlisted labels have price zero. A common label receives the same
price from either list.
\begin{align*}
 D_j\ (S)&:\quad d_0+\iota a_1+(1-\iota)a_2+2a_3+2ja_4+2j^2a_5,\\
 D_j\ (T)&:\quad -(1-\iota)a_1-\iota a_2+2(n-j)^2a_5,\\
 B_j\ (A)&:\quad -a_3-ja_4-j^2a_5,\\
 D_j\ (H)&:\quad \iota a_6+(1-\iota)a_7+ja_8,\\
 B_j\ (V)&:\quad d_0-a_6-a_7-(n+j)a_8,
\end{align*}
where
\[
\begin{aligned}
 (a_1,\ldots,a_4)&=(-1972263664,-1973892742,-1344847441,1109412),\\
 (a_5,\ldots,a_8)&=(-227,-168869192,-170606032,814312).
\end{aligned}
\]
These are multipliers of the eight relations in an equivalent
basis. The program checks nonnegativity, verifies the lower price
one on every folded position and evaluates $C$ at the displayed
fraction. This dual applies even without site caps. It remains to
show that the prescribed lists can be attained.

\subsection{Closing the gap by an exact correction}

Let $A_0$ be the incidence matrix of either block and $b_0$ its
target vector. The two matrices have sizes
$3053\times358504$ and $490\times16807$. The relations give
respectively five and three independent left null vectors.
For the first block, inspecting three distinct axial labels forces
the three axial coefficients of a zero combination to vanish.
The two parities on the first diagonal range then settle the rest.
For the second, inspect two distinct labels of $V$ and one of $H$.

Here is the rank test of \texttt{rank3072.py}. Put $B_0=A_0A_0^T$,
$d=10^4$, $r=2\cdot10^7$. With $h=5$ or $3$ respectively, choose
an integer matrix $P$ with $h$ columns and a square integer matrix $Z$.
The sole numerical acceptance condition on the inverse proposal is
\[
 d\|Z\|_\infty+
 \|(dB_0+PP^T)Z-drI\|_\infty<dr,
\]
where the norms are maximum absolute row sums. The matrices are
proposed by rounding $1024$ times an orthonormal basis of the known
null space and $r$ times the inverse of $B_0+PP^T/d$.
All tests on these proposals use integer arithmetic with size checks.
For reference, one run gives
\[
\begin{array}{crr}
 &\|Z\|_\infty &\|(dB_0+PP^T)Z-drI\|_\infty\\
 Q&538325&7226797048\\
 R&1215166&247415278
\end{array}
\]
The inequality and the geometric series for an inverse imply
$\|(B_0+PP^T/d)^{-1}\|_\infty<1$. The matrix is positive
semidefinite, hence all its eigenvalues exceed one.
The space of eigenvectors of $B_0$ with eigenvalues at most one
therefore spans a space of dimension at most $h$, since otherwise
it meets $\ker P^T$ nontrivially. The known null vectors exhaust
this space. Thus $b_0$ belongs to the range of $A_0$ and every
nonzero singular value of $A_0$ exceeds one.

Multiply the direct witness by $200000000/199999999$, writing $x$
for its orbit variables. The program \texttt{correct3072.py}
checks that the support is exactly the two blocks, that every
variable exceeds $5\cdot10^{-8}$ and that, on each block,
\[
                         \|A_0x-b_0\|_2^2<10^{-16}.
\]
The minimum norm correction to $A_0x=b_0$ has Euclidean norm
below $10^{-8}$. It can also be taken rational, by solving the
consistent rational equations in the row space. Each orbit variable
stays positive. The per-site correction has magnitude below
$2\cdot10^{-8}$ even for a two-element orbit.

The prescribed labels now satisfy every corresponding basic cap.
The other axial loads before rescaling are at most $1.467$ by
direct summation. All these and the nonbasic lines remain feasible,
since
\[
      1.993\,\frac{200000000}{199999999}+2n\cdot10^{-8}<2 .
\]
The site weights remain below $0.03$. The corrected mass equals
the dual cost, proving Theorem~\ref{r-th:3072}. The stored table is
the direct witness. The exact optimum is specified by that table
and the two minimum norm corrections.

\clearpage
\section{An integer packing with all directions constrained}\label{sec:wave}

\begin{theorem}\label{finalbound}
For each $\epsilon\in\{0,1\}$,
\[
 \liminf_{n\to\infty}\frac{D_\epsilon(n)}n
 \ge \frac{18736289061754}{16441671680000}\,\pi\sqrt{\frac{20000}{197475}}
 >1.139321821911 .
\]
\end{theorem}

The construction assigns a target mass to each site and visits the sites in
a fixed order. At the time of a visit, only pairs of earlier sites can
prevent a selection. An order defined by nested ellipses makes this constraint
accessible to a finite calculation. We first derive the two inequalities
used in that calculation, then describe the certificate and its verification.
All numerical tests concern a fixed partition of the unit square, independent
of the board size.

\subsection{From the ordered sweep to a checkerboard criterion}

Prellberg's ordered sweep theorem \cite[Theorem~2]{wave} allows us to
omit sites of mass zero and to order the remaining sites arbitrarily
before the trials. Let $A_L$ be the mass on a line $L$, and let $R_p$
be the sum of $m_i m_j$ over unordered pairs of earlier sites collinear
with $p$. If $\max m_i=O(1/n)$ and, for some fixed $0<\eta<1/4$,
\[
 A_L\le 2-\eta \quad\text{for every line},\qquad
 R_p\le(1-2\eta)\log n\quad\text{for every listed site},
\]
the sweep produces a legal set of expected size $\sum_i m_i-o(n)$.

On a fixed square mesh in $[0,1)^2$ take a nonnegative step function $h$,
constant on half-open cells and extended by zero. For a primitive direction
$(a,b)$ set $q(a,b)=1$ when both coordinates are odd
and $q(a,b)=2$ otherwise. We require
\begin{equation}\label{eq:octline}
 \int_{\mathbb R}h(p+t(a,b))\,dt\le 2q(a,b)
\end{equation}
for every $p$ and every primitive direction. Order the sites by decreasing
$\tau$, where the sublevels of $\tau$ are filled ellipses clipped to
the square and the levels lie on the corresponding ellipse boundaries.
The function $\tau$ can be extended arbitrarily outside the square. Put
\[
 f_p(e)=\int_{\mathbb R} h(p+te)\,\one_{\{\tau(p+te)\ge\tau(p)\}}\,dt,
 \qquad
 J(p)=\int_{-1}^1\!\big[f_p((1,u))^2+f_p((u,1))^2\big]\,du .
\]
The parameter $t$ measures displacement along the larger coordinate of
$e$ in the definition of $J$. The second requirement is $J(p)\le K$
wherever $h(p)>0$. Together the requirements imply
\begin{equation}\label{eq:octbound}
 \liminf_{n\to\infty}\frac{D_\epsilon(n)}n
 \ge \left(\frac12\int h\right)\min\left\{1,\pi\sqrt{\frac{2}{3K}}\right\}.
\end{equation}

Indeed, take $s>0$ strictly below the indicated minimum. At the centre
$p=((i+1/2)/n,(j+1/2)/n)$ of each site of the chosen colour put mass
$s h(p)/n$, breaking ties in the order arbitrarily. Summing cell by
cell gives total mass $sn\int h/2+O(1)$. Along a line with primitive
direction $(a,b)$ consecutive sites of this colour differ by
$q(a,b)(a,b)/n$. The line crosses a bounded number of cells, so its mass
is at most $2s+O(1/n)$ by \eqref{eq:octline}. Splitting also at the
ellipse boundary, the preceding mass on this line through $p$ is at most
\[
 \frac{s}{q(a,b)j}f_p((a,b)/j)+O(1/n),\qquad j=\max(|a|,|b|).
\]
Its contribution to $R_p$ is bounded by half the square of that
expression. There are $O(j)$ directions at height $j\le n$ and each
leading term is $O(1/j)$, so the errors sum to $O(1)$.

For a function $g$ of bounded variation on $[-1,1]$ we use
\[
 \sum_{j\le n}\frac{1}{j^2}
 \sum_{\substack{|r|\le j\\ (j,r)=1}}
 \frac{g(r/j)}{q(j,r)^2}
 =\frac{3}{\pi^2}\log n\int_{-1}^1g(u)\,du+O(1).
\]
M\"obius inversion gives coefficient $6/\pi^2$ without the spacing
factor. Restricting both entries to be odd restricts the divisors to
odd integers, with inverse-square M\"obius sum $8/\pi^2$. Odd numerators
and denominators each supply a factor $1/2$, giving $2/\pi^2$. The
Riemann sum errors are bounded by a constant times
$\|g\|_\infty+\operatorname{Var}(g)$ before dividing by the squared
denominator, so the errors after inversion are summable. Now use
$q^{-2}=1/4+(3/4)\one_{\{\text{both odd}\}}$.
The squared chord functions in $J$ have uniformly bounded variation
in $u$. At fixed $t$ the varying point crosses only a bounded number
of cell edges and ellipse arcs. Integrating over $|t|\le1$ and then
squaring preserves a uniform bound on variation. Counting the diagonals
twice only increases the estimate. Thus
\[
 R_p\le \frac{3s^2}{2\pi^2}K\log n+O(1).
\]
The strict inequalities on $s$ give a common $\eta$ in the sweep theorem
for all sufficiently large $n$. Some outcome attains at least the
expected size. Taking the supremum over $s$ proves \eqref{eq:octbound}.

\subsection{The density, its projections and the order}

The certificate uses four successive symmetric arrays $H$ of size
$l=56$ with zero-based indices. Before any deletions the density is
$H_{\lfloor lx\rfloor,\lfloor ly\rfloor}/U$ with $U=10000$. The arrays
are given in the four verifier sources listed below. Each has maximum
$B=147995$, largest row sum $2239956$ and diagonal maxima $908849$ and
$1119982$. We use $K=6.5825$ throughout.

For a primitive normal $(A,F)$ with $A\ge F>0$ the left hand side
of \eqref{eq:octline}, with direction $(F,-A)$ and intercept
$Ax+Fy=z/l$, equals
\[
  \frac{1}{lAFU}\sum_{i,j} H_{ij}
  [\min(A,v)-\max(0,v-F)]_+,\qquad v=z-Ai-Fj.
\]
This follows by integrating a cell along its section. Reflection of
the second index treats the other sign and transposition treats
$F>A$. This expression is affine between successive integer $z$,
and it never exceeds $B/(AU)$, where $B=\max H_{ij}$. Thus the
only tests needed besides axial row sums are at integer offsets
$0\le z\le l(A+F)$ with $2q(A,F)AU<B$. For $A=F=1$ these are
the diagonal sums divided by $lU$. Both the integer verifier and an
independent program check all these inequalities.

We vary both the aspect ratio and the centre of the ellipses,
following Uyar's use of a variable aspect ratio for the ordinary
square \cite{uyar}. Set $D_0=2-x-y$ and $W=|x-y|$. Define $\tau(x,y)$ to be the unique solution in $[0,4]$ of
\[
 t=D_0^2+2\lambda(t)D_0+\nu(t)W^2.
\]
Interpolate linearly between the triples $(T_j,A_j,B_j)/1000$ stored as \texttt{T,AA,BB} in the verifier. The knots $T_j$ run from zero to 2400 in steps of 100, then to 4000 in steps of 200. We have $|A_j|\le200$, $310\le B_j\le3250$, $A_0=A_{32}=0$, $B_{32}=1000$. With $\rho=\Delta T$, $c=\Delta A$, $b=\Delta B$, the verified conditions $4c<\rho$ and $2c+b<\rho$ guarantee strict increase of the left side minus the right. Indeed $0\le W\le\min(D_0,2-D_0)$ and the maximum of $2cD_0+bW^2$ occurs at $(0,0),(1,1)$ or $(2,0)$, by convexity on each half when $b\ge0$ and by setting $W=0$ otherwise. The endpoint signs follow from $D_0^2+W^2\le4$. Sublevels are therefore clipped ellipses centred at $(1+\lambda/2,1+\lambda/2)$ with unit diagonal and off-diagonal $\gamma=(1-\nu)/(1+\nu)$ after rescaling the matrix. Write $Z=2\lambda/(1+\nu)$. At $t=0$ the ellipse reduces to the single point $(1,1)$.

\subsection{An integer enclosure for the angular score}\label{sec:integer-angular}

Each box is tested against a full array before deleting any mass.
The test bounds $J$ everywhere on the closed box, including its
edges. A failed test leads to subdivision or, at depth nine, to
deletion. Since the order stays fixed, deletions only decrease the
nonnegative chord integrals. We describe the common verifier first
and specify which boxes to test for each array below.

Following the signed row increments of \cite[Section~5]{wave}, we
write each chord as two sums of one-dimensional integrals. To control
a continuum of slopes we interpolate at the eight corners of a box
in position and reciprocal slope. Interpolating before we square lets
the same spatial point serve as the receiver for all directions.

Dilate the square to side $M=lS$ with
$S=65536$.
Replace $h$ by $H$. Every chord integral is thereby
multiplied by $MU$. At depth $k$ a tested square has side $d=S/2^k$.
Only the upper triangular half is needed by transposition. A diagonal square is tested in full, and a test above the diagonal applies to its transpose.

\paragraph{Enclosure of the ellipse matrix.}
On $[X,X+d]\times[Y,Y+d]$ with $X\le Y$, use the ranges
\[
 D_0=2M-x-y\in[2M-X-Y-2d,2M-X-Y],\quad
 W=|x-y|\in[\max(0,Y-X-d),Y-X+d].
\]
At each knot enclose
\[
 F_j=1000D_0^2+2A_j M D_0+B_jW^2-T_j M^2
\]
term by term. Skip segments where the lower bound at $j+1$ is positive or the upper bound at $j$ negative. For the others use the two lower bounds $n,r'$ at $j,j+1$ and then the two upper bounds. The affine crossing fraction is bounded below and above respectively by $n/(n-r')$, taking zero when $n\le0$ and otherwise one when $r'\ge0$. This follows by comparing the two affine bounds with the true strictly decreasing function on the segment. For instance, if an upper bound at $j$ vanishes, a true crossing on this segment can only occur at $j$, by strict decrease. Both $\gamma$ and $Z$ are linear fractional in this parameter with positive denominator. Take their hull over the endpoint fractions and surviving segments after truncating towards zero to six decimals and expanding by $10^{-6}$. The verifier checks $|\gamma|\le.53$, $|Z|\le.31$. Denote the interval widths by $\Delta,\Lambda$.

\paragraph{Ray representation.}
By reflections and transposition make a ray point right with slope
$0<w<1$, changing the sign of $\gamma$ for a single reflection.
Use $X,Y$ for the lower coordinates of the transformed box.
Write $(c_x,c_y)$ for the transformed reference point $(M,M)$, and set
$A=c_x-x$, $D=c_y-y$. Let $s_x,s_y$ be $+1$ on unchanged coordinates and $-1$ on reflected coordinates. The true centre is shifted by $(M\lambda/2)(s_x,s_y)$. The earlier part of the ray starts at abscissa
$\max(x,L_*)$, up to a point of measure zero, where direct substitution
in the quadratic form gives
\[
   L_*=x+\frac{2A(1+\gamma w)+2D(w+\gamma)+MZ(s_x+ws_y)}{1+w^2+2\gamma w}.
\]
Let $h_j$ denote row $j$ after reflection, $h_l=0$,
$\delta_j=h_j-h_{j-1}$, and $P_f(z)=\int_z^M f(u)\,du$ for
$0\le z<M$, with zero value for $z\ge M$.
For $r=\lfloor Y/S\rfloor$ and any $0\le L\le\max(x,L_*)$,
an upper bound for the ray integral is
\[
     P_{h_r}(L)+\sum_{j=r+1}^{l} P_{\delta_j}(\max(L,q_j)),
       \qquad q_j=x+(jS-y)/w .
\]
This telescoping formula extends the starting row downwards and
adds only nonnegative mass before the true start. Rows crossed before
$L$ throughout the box can be merged with the starting row.
Crossings at or beyond $M$ contribute zero.

\paragraph{A lower bound on the starting abscissa.}
For $a/N\le w\le(a+1)/N$ with $a\ge1$ let $E$ be corner interpolation
in $(x,y,1/w)$. The weight of the larger slope at $w=(a+t)/N$ is
$\theta=t(a+1)/(a+t)$, with $0\le\theta-t\le1/(4a)$.
For fixed $\gamma,Z$ the expression $L_*$ is affine in $x,y$. At a fixed receiver let $A',D'$ use the true centre, so $|A'|,|D'|\le1.1M$. Put $\sigma=\sqrt{1-\gamma^2}$ and $u=(w+\gamma)/\sigma$. Then
\[
 L_*=x+2\operatorname{Re}\left(\frac{A'-\mathrm i(D'+\gamma A')/\sigma}{1-\mathrm i u}\right).
\]
The numerator has modulus at most $1.1M\sqrt{2/(1-.53)}$, so the first two slope derivatives are bounded by $6M,14M$ respectively. Interpolation in $w$ costs at most $7M/(4N^2)$ and replacing $t$ by $\theta$ costs $6M/(4aN)$. At each angular endpoint, minimise over $Z$ first by the sign of $s_x$, then over $\gamma$ by the sign of
\[
 (1-w^2)(D-wA)-wMZ(s_x+ws_y).
\]
The interval and its reflected version enclose every receiver, so spatial interpolation of the corner minima is a lower bound for the affine formula with the receiver's actual parameters. Subtract the ceilings
of the two errors from the computed start and one further unit for
truncation toward zero. This gives $L_k$ with $E L_k\le L_*$.
Alternatively use $L_k=x_k$ at all corners. The code uses the ellipse estimate when the sign test at the box centre with midpoint parameters favours it, falling back to $x_k$ if any estimate is negative. The validity of the bound is independent of this choice. Thus $L=E L_k$ is always valid. If $\min L_k>X+d$ we may
merge all rows crossed through ordinate $Y+(\min L_k-X-d)a/N$.

\paragraph{A sharper estimate within one segment.}
If just one segment remains, the verifier uses the dependence between position and parameters. In the original coordinates set $n=F_j$ and $V_0=\rho M^2-2cMD_0-bW^2$. Then
\[
 \begin{gathered}
 P=B_j V_0+b n,\quad V=1000 V_0,\quad C=2(A_j V_0+c n),\\
 G=V+P,\qquad \gamma=(V-P)/G,\quad Z=C/G.
 \end{gathered}
\]
Reflect after evaluating these quantities. Use spatial bilinear interpolation $E$ at fixed slope. Since $D_0^2-W^2=4(M-x)(M-y)$, $G$ is bilinear. Its extrema $G_-,G_+$ occur at corners. The numerator interpolation errors are bounded by $1000|b|d^2$ and $(1000|c|+|c B_j-b A_j|)d^2$ respectively by expansion and $\operatorname{Var}x+\operatorname{Var}y\le d^2/2$. To pass from numerators to ratios, write the exact interpolated numerator as the product of the means of the denominator and the ratio, plus their covariance. The absolute covariance of two bounded variables is at most one quarter of the product of their ranges by Cauchy--Schwarz. For corner parameters $\gamma_i,Z_i$ truncated to six decimals this gives
\[
 \begin{aligned}
 |\gamma-E\gamma_i|&\le10^{-6}+[1000|b|d^2+\Delta(G_+-G_-)/4]/G_-=e,\\
 |Z-EZ_i|&\le10^{-6}+[(1000|c|+|c B_j-b A_j|)d^2+\Lambda(G_+-G_-)/4]/G_-=e'.
 \end{aligned}
\]
Round both upwards to multiples of $10^{-6}$. Write $t=L_*-x$, $v=1+w^2+2w\gamma$ and $s=s_x+ws_y$ with indexed versions at corners. Set
\[
 U_i=wA_i^{(0)}+D_i^{(0)}-wt_i
 =\frac{(1-w^2)(D_i^{(0)}-wA_i^{(0)})-wM Z_i s}{v_i},
\]
where $A_i^{(0)},D_i^{(0)}$ mean the corner values of the reference differences $A,D$ without centre shifts. Then
\[
 v(t-Et_i)=2((\gamma-E\gamma_i)EU_i-\operatorname{Cov}(\gamma_i,U_i))+Ms(Z-EZ_i).
\]
Since $v_i\ge1-.53^2$ and $(1-w^2)(1+w)\le32/27$, $|U_i|\le3M$. The range of $U_i$ is at most $(2d+2M\Lambda+6M\Delta)/(1-.53^2)\le3d+3M\Lambda+9M\Delta$. Thus subtract the ceiling of
\[
 3\big(3Me+Me'+\Delta(3d+3M\Lambda+9M\Delta)/4\big)
\]
as an additional error when using corner parameters. Angular interpolation is performed first at the actual receiver.

\paragraph{Signed row bounds.}
Revert to trilinear interpolation. For a row increment $f=\delta_j$, we need an upper bound for $P_f(\max(L,q_j))$. Floor the eight corner values of
$q_j$ to $q_k$. Since $q_j$ is trilinear, $E q_k\le q_j\le E q_k+1$.
Write $z_k=\max(L_k,q_k)$, $z=\max(E L_k,q_j)$ and
$d_\pm=\max_k[\pm(L_k-q_k)]_+$. Then
\[
 E z_k-g\le z\le E z_k+1,\qquad
 g=\min\{d_+,d_-,\lceil(d_++d_-)/4\rceil\}.
\]
Indeed the secant error for the positive part on $[-d_-,d_+]$ is
$d_+d_-/(d_++d_-)$ when the denominator is positive, and zero
otherwise. This is bounded by $g$. The initial row uses $z_k=L_k$
and both errors zero.

With $u=\max z_k$ and $v=\min z_k$, the argument error for $P_f$
costs at most
\[
 e_f=\max\left(\|f\|_\infty,\ g\sup_{[\max(0,v-g),u]} f_+\right).
\]
Indeed motion to the right costs at most one unit times the absolute height. Motion to the left can only gain from positive height on the indicated interval. The program includes the cells of both endpoints. In the initial row both errors vanish. When $u-v\le S$ there is at most
one interior kink $b$ in $[v,u]$. The same secant estimate yields
\[
 P_f(E z_k)\le E P_f(z_k)+[f(b+)-f(b-)]_+
       \min\{u-b,b-v,\lceil(u-v)/4\rceil\},
\]
omitting the correction on affine pieces. Add both errors to every
corner value. For $S<u-v\le 8S$ and $v<M$, sum the kink allowances over all interior knots using the decomposition of a piecewise linear function into an affine function and hinges. This gives one interpolated bound after adding $e_f$. Another valid bound at all corners is the maximum of $P_f$ over $[\max(0,v-g),u+1]$, attained at an endpoint or grid point. Take this constant bound when it is no larger than the minimum of the eight corrected corner values. For $u-v>8S$ or $v\ge M$ use only the constant bound. The initial row uses $[v,u]$ for the maximum.

\paragraph{Near-horizontal rays.}
In the first bin $0<w<1/N$ replace $x$ in $\max(x,L_*)$ by the lower
endpoint $X$ outside the fraction. For fixed $A,D,\gamma,Z$ the remaining
nonnegative term is the positive part of an affine numerator divided
by a positive convex denominator. Its minimum occurs at an endpoint
in $w$, by concavity after subtracting a nonnegative multiple of the
denominator from the numerator. Linear-fractional dependence on
$\gamma$ likewise gives a minimum at an endpoint. Minimise in $Z$ by the sign of $s_x$. For each of the four possibilities take the smallest $A$ and the endpoint of $D$ minimising
$D(w+\gamma)$, then round down. Use the constant lower start so obtained
and $q_j\ge X+(jS-Y-d)N$ to maximise each signed suffix term separately.
Cap the sum over the two rays by $BM$.

\paragraph{Summing the angular bins.}
Add the opposite rays at corresponding corners after undoing their
reflections. The interpolant bounds the nonnegative chord from above,
so Jensen's inequality bounds the square by the interpolant of the
squares. Let $A_0,A_1$ be the chord bounds at the two slopes at one
spatial corner. The angular mean of this interpolant is at most
\[
        (A_0^2+A_1^2)/2+[A_1^2-A_0^2]_+/(6a),
\]
because $\theta-t=t(1-t)/(a+t)$. With $Q=1024$ round the last factor
up to a multiple of $1/(2Q)$. At depth $k$ put $N_0=32\cdot2^k$,
take $N=4N_0$ on $[0,1/8]$ and $N=N_0$ on $[1/8,1]$.
Use respective bin weights $1$ and $4$. Add the contributions of both
slope signs and both axes separately at each spatial corner.
If all four sums after multiplication by $2Q$ are at most
$\lfloor KU^2 M^2(4N_0)(2Q)\rfloor$, the whole box passes.
Otherwise quarter it, discarding the box if depth nine has been reached. At depth three the test is skipped and all boxes split.

\subsection{Integer ranges in the verifier}
In this certificate $M\le2^{22}$, $N\le2^{17}$, $l\le56$,
$B\le150000$, $\rho\le200$, $|c|\le400$, $|b|\le3000$. Each knot bound has magnitude below $13000M^2$ and all differences are below $26000M^2$, within signed 64 bits. The segment denominators are positive and $V_0\ge M^2$ by integral slack at the three extrema used above. Hence $G_-\ge1000M^2$. The wide products $P,V,C$ and their analogues at clamped fractions have magnitude below $2^{73}$ before scaling by $10^6$. The error numerator products for $e,e'$ are below $2^{100}$ and the rounded errors in millionths are below $10^{10}$ by $d\le M/56$ and $G_+/G_-<3\cdot10^4$ (use $V_0\le4800M^2$ and $G\le4250V_0$). The spatial correction numerator is below $2^{102}$. The sum of the two reference products before multiplying by $2N$ in the intersection calculation is bounded by $3.06\cdot10^6MN$. The two corresponding terms of the centre sign test total at most $12.24\cdot10^6MN$ within signed 64 bits, using $N\le65536$ and $M=3670016$. The centre correction, derivative and full intersection numerator use signed 128 bits and are below $2^{105}$ in magnitude. For the crossing quotients the code
multiplies $0\le x\le MN$ by $\lceil2^{63}/a\rceil$ in a wide integer
and shifts right by $63$. This computes $\lfloor x/a\rfloor$ exactly
as $x/2^{63}<1/a$.

We also bound the temporary product of a height and a gap, computed before the choice of a constant bound. The crossing arguments are at most $M(1+N)$, and a nonnegative corrected starting abscissa is below $12M$ by the intersection formula with denominator at least $1-.53^2$. Thus even the largest temporary height-gap product is bounded by $150000 M(1+65536)<2^{56}$. Each suffix integral has magnitude at most $MB$. For single-kink or affine additive corrections $u\le M+S$ and $g\le (M+S)/2+1$, using $0\le L_k,q_k\le z_k$. Each such corrected term has absolute value at most $3MB$. In the multi-kink case $u\le M+8S$ and all temporary allowances fit in signed 64 bits, since each of at most eight jumps costs at most $4BS$ and the argument error costs at most $(M+8S+1)B$. If the additive bound is used, its minimum at the eight corners is below the constant bound $\le MB$. The range across corners is at most $2MB$, so the same absolute bound $3MB$ holds. Adding $2(l+1)$ such terms gives
less than $2^{48}$. The squared angular sums are bounded by
$2^{96}\cdot4(4N_0)(2Q)\le2^{126}$. Here the two nonnegative coefficients after angular rounding still sum to $2Q$ in each bin before weighting. The angular threshold products
and preliminary squared mass comparisons are below $2^{124}$ using
$\sum H_{ij}<7.2\cdot10^7$ and comparison numerators below $120000000$
at denominator $10^8$. All these products fit signed 128-bit integers.

\subsection{Local changes and the final mass}\label{sec:sweep-replay}

\paragraph{Why a local test suffices.}
Suppose a new array adds a nonnegative increment supported on
$\{\tau\le t_0\}$. For a receiver with $\tau(p)>t_0$ the increment
cannot affect $f_p$, which counts only points with $\tau\ge\tau(p)$.
For the remaining receivers test the new array in full, ignoring
all previous deletions. This gives an upper bound even if a previously
deleted region regains some mass. Check the line inequalities globally
at every stage.

\paragraph{The four arrays.}
The initial array is the constant \texttt{H} in \texttt{checker56.cpp}.
Index the changes from the corner $(1,1)$, so position $(a,b)$ means
entry $(55-a,55-b)$. The successive increments, with all omitted
entries zero, are
\[
 \begin{pmatrix}
 2&0&135&0&161&264\\
 0&0&0&0&0&0\\
 135&0&18&0&73&0\\
 0&0&0&0&20&149\\
 161&0&73&20&30&115\\
 264&0&0&149&115&166
 \end{pmatrix},
 \qquad
 \begin{pmatrix}
 9&0&75\\
 0&85&0\\
 75&0&169
 \end{pmatrix},
 \qquad (94).
\]
Their sums are $2050$, $413$ and $94$. Use respective cutoffs
$t_0=0.04,0.011,0.0014$. In the unit-square coordinates put
$\xi=56(1-x)$ and $\upsilon=56(1-y)$. On the first interpolation
interval $\lambda(t)=-1.18t$ and $\nu(t)=3.25-0.1t$. Thus the sublevel
at $t=t_0$ is given by
\[
 F(\xi,\upsilon)=(\xi+\upsilon)^2+\nu(t)(\xi-\upsilon)^2
       +112\lambda(t)(\xi+\upsilon)-56^2 t\le0 .
\]
For the three cutoffs, substitution at the four corners of $[0,d_0]^2$
with $d_0=6,3,1$, respectively, gives strictly negative values.
Convexity puts the entire increment inside the sublevel.
For a cell $[a,a+1]\times[b,b+1]$ with $a\ge b$ the minimum of $F$
is bounded below by
\[
 (a+b)^2+\nu(t)(a-b-1)_+^2
       +112\lambda(t)(a+b+2)-56^2t .
\]
Testing all cells with nonpositive lower bound gives the root counts
in the table. Reflection across the main diagonal covers the other half.

\paragraph{Measured losses.}
A leaf at depth nine contributes $H_{ij}$ units of mass, each of size
$1/(56^2 U\,4^9)$. A discarded leaf with unequal coordinate indices counts twice, and one with equal indices counts once. The root and leaf counts below precede reflection. The
losses include reflection.
\begin{center}
\small
\begin{tabular}{@{}lrrrr@{}}
\toprule
Source & $\sum H_{ij}$ & Roots & Discarded leaves & Loss in units\\
\midrule
\texttt{checker56.cpp} & 71472222 & 1596 & 2181 & 393796998\\
\texttt{incr.cpp}      & 71474272 &   41 &    0 &         0\\
\texttt{more.cpp}      & 71474685 &   12 &    1 &      3234\\
\texttt{corner.cpp}    & 71474779 &    3 &  247 &   1607424\\
\bottomrule
\end{tabular}
\end{center}
At the second change the root $(0,0)$ has height $3234$ and each
of the eleven other roots has height at least $4486$. The single
discarded leaf therefore lies in $(0,0)$. The last test covers this
whole root, so the last deletion list replaces the one-leaf list.
This restoration also lies in the last sublevel.

More explicitly, start with the initial array and erase its failed
leaves. Add all three increments, then erase the last failed leaves.
For a point outside the first sublevel the initial test applies.
Between successive cutoffs the corresponding local test applies,
since the later increments are invisible there. In the second
sublevel outside the last, no failed leaf of the second test remains.
Within the last sublevel the final test applies wherever the resulting
density $h_*$ is positive. Thus $J(p)\le K$ on its positive cells.
The full final array dominates $h_*$ on every line. Using the fixed
mesh of order $56\cdot 2^9$ gives
\[
 \frac12\int h_*
 \ \ge\
 \frac{71474779\cdot4^9-393796998-1607424}{2\cdot56^2 U\cdot4^9}
 =\frac{18736289061754}{16441671680000}.
\]
Equation~\eqref{eq:octbound} now proves Theorem~\ref{finalbound}.
For the strict decimal comparison one can square both sides and use
the rational lower bound
\[
 \pi>16\sum_{i=0}^{11}\frac{(-1)^i}{(2i+1)5^{2i+1}}
      -4\sum_{i=0}^{4}\frac{(-1)^i}{(2i+1)239^{2i+1}},
\]
from Machin's identity and the alternating series for the arctangent.

\paragraph{Reproduction.}
Run \texttt{sh lower/corner/Verify.sh} from the directory containing
\texttt{lower}. The four source directories under \texttt{lower} are,
in table order, \texttt{terminal/old}, \texttt{terminal},
\texttt{terminal2} and \texttt{corner}. The wrapper compiles the
programs, compares each output with the corresponding
\texttt{replay.txt} and runs the separate Python checks. The measurement
programs retain exploratory loss limits. Their expected exit codes are
$1,0,1,1$, respectively, after printing the losses. The proof uses the
measured losses above. The preliminary target in the C++ sources plays
no role in the decimal comparison. The Python checks cover projections,
array changes, subdivision counts and arithmetic. Only the C++ runs
verify the angular enclosures.

\appendix
\clearpage
\section{How far can one modular conic go?}\label{app:conic}
A nonsingular conic over a finite field has at most two points on any line.
When its points are lifted to a large board, a residue can occur
several times. How much freedom do these extra copies provide?
For ordinary square windows, related bounds from projections and
reflection orbits appear in \cite{orbit,conic}. Here we account for
the coupling of the two coordinate parities. We use $p$ for a prime
throughout this appendix.

Take an odd prime $p$ and a fixed colour $\epsilon$ on $[0,n)^2\cap\mathbb Z^2$, so $x+y\equiv\epsilon\bmod 2$. Call a set legal if no three sites lie on a real line. Let $C_p(n,\epsilon)$ be the largest legal size supported over one nonsingular affine conic over $\mathbb F_p$, meaning that its projective closure is nonsingular. Choose the conic freely. Repeated residues are allowed.

\begin{theorem}
Uniformly for $1\le n\le4p$, put $t=n/p$, $f=t-\lfloor t\rfloor$. As $p\to\infty$,
\[
 C_p(n,\epsilon)=p
 \begin{cases}
 t^2/2,&t\le2,\\
 t-f(1-f),&2\le t\le4
 \end{cases}
 +O\big(p^{3/4}\log^2p\big).
\]
For $4p<n\le Kp$ with fixed $K$, the second expression is still an upper bound with an implied constant depending on $K$. For $n=2p,3p,4p$ the construction has size at least $n-O(1)$.
\end{theorem}

Thus this family achieves a limiting ratio of one at whole periods
$2,3,4$. Throughout the stated range the ratio for comparable $p,n$
has upper limit at most one, strictly below the bound in Theorem~\ref{finalbound}.

\subsection{Upper bounds}
\paragraph{Uniform distribution.}
Write $E_p=p^{3/4}\log^2p$. A conic has $p+O(1)$ affine points. Each nontrivial linear character sums to $O(p^{3/4})$ on these points. For completeness, the rank-one case is affinely equivalent to a parabola and follows by squaring a quadratic Gauss sum. In rank two translate and diagonalize to $aX^2+bY^2=c$ with $abc\ne0$. Expanding the equation by additive characters and completing the squares gives a unit multiple of
\[
 K(u,v)=\sum_{s\ne0}\exp(2\pi i(us+v/s)/p),\qquad u=-c\ne0.
\]
The two quadratic Gauss sums have product independent of $s\ne0$ since the quadratic-character factors cancel. At frequency zero the extra term is $p$, with the remaining sum bounded by one. Orthogonality gives $\sum_{u,v}|K(u,v)|^4\le3p^4$, since nonzero sums of two nonzero field elements and the corresponding reciprocal sums determine the unordered pair, and vanishing sums contribute at most $(p-1)^2$ pairs of pairs. The orbit $(du,v/d)$, $d\ne0$, has $p-1$ terms of equal magnitude. This proves the bound. 

Thus counts in products of arithmetic progressions with invertible steps and lengths $O_K(p)$ are their area divided by $p$, up to $O_K(E_p)$, counting repetitions. Indeed the normalized Fourier coefficients of each progression have $\ell^1$ norm $O_K(\log p)$ by the geometric progression bound. This applies after any invertible affine coordinate change. Splitting by the two possible parities of $x$ gives the upper bound $n^2/(2p)+O_K(E_p)$ immediately.

\paragraph{A loss near the ends of a diagonal.}
Suppose $n\ge2p$ and one diagonal form, say $x+y$, has kernel direction off the projective conic. A reflection of the physical board handles $x-y$. For offsets $d=x+y$ of the selected parity in an interval of length $O_K(p)$ the sum of residue fibre sizes is their number plus $O_K(E_p)$. Every nonempty fibre has two points except for at most two tangent offsets modulo $p$, since the equation in the other coordinate is quadratic with nonzero leading coefficient and nonzero discriminant polynomial. The line cap two therefore bounds the occupancy of the central offsets $p\le d\le 2n-2-p$ by $n-p+O_K(E_p)$.

The sites on the short diagonals $0\le x+y<p$ lie in $[0,p)^2$
outside $[\lceil p/2\rceil,p)^2$. Subtracting the two rectangle
counts gives at most $3p/8+O(E_p)$ sites on one colour. Reflect
both coordinates for the opposite end. Together with the central
offsets this gives $n-p/4+O_K(E_p)$, sufficient since $f(1-f)\le1/4$.

\paragraph{The remaining conics.}
Both diagonal kernel directions must now be at infinity on the conic. The quadratic part is proportional to $x^2-y^2$ and the equation is
\[
 (x-b)^2-(y-c)^2=a,\qquad a\ne0.
\]
Reflecting the residue coordinates independently in $b,c$ partitions it into orbits of four points, apart from at most four exceptional residues that cost $O_K(1)$ sites. For each orbit let $X_i$ be the number of physical first coordinates of parity $i$ over its two first-coordinate residues. Define $Y_i$ similarly. In this orbit the occupied sites are bounded by
\[
 2\sum_{i=0,1}\min(X_i,Y_{i+\epsilon}),
\]
with subscripts modulo two. Each eligible row and column has capacity two, and their pairing must respect colour.

Under a uniform choice of orbit each $X_i$ has mean $t+O_K(E_p/p)$, and likewise for $Y_i$. In fact uniform independent residue coordinates give mean $t+O(1/p)$ by counting the lifts of each parity and counting both reflections with multiplicity. Fixed residues affect these means by $O_K(1/p)$. The pair of counts $X_i,Y_{i+\epsilon}$ has the same joint distribution as in that independent experiment up to total variation $O_K(E_p/p)$. This follows from rectangle counting since each base coordinate splits into a bounded number of intervals and parity classes where its count and the count of its reflection are constant. A uniform nonexceptional conic point gives a uniform orbit.

For independent integer variables of respective means $t+O(1/p)$, the expected absolute difference is at least $2f(1-f)-O(1/p)$. Holding one variable fixed, the convex function on the integers extends by linear interpolation to a convex function on the real line. Jensen thus allows each independent variable to be replaced by a random choice between its two neighbouring integers with the same mean. Its mean can then be shifted to $t$ at an expected absolute cost $O(1/p)$ by monotone coupling. Two independent roundings of $t$ differ with probability $2f(1-f)$. The minimum identity and the $p/4+O(1)$ orbits give the claimed upper bound. The previous diagonal loss suffices since $f(1-f)\le1/4$.

\subsection{A joint construction}
Use $(x-b)^2-(y-b)^2=a$ for any nonzero $a$. Both diagonal forms are injective on its residues by the factorization into two factors of product $a$. A real collinear triple must have two sites of the same residue, because three distinct reductions would be collinear on the nonsingular conic. When $n\le2p$ keep every site of the target colour on this conic. Any repeated pair then differs by $p$ in absolute value in both coordinates, since $p$ is odd. Its diagonal line meets no other residue and that fibre has at most two sites. Rectangle counting proves the lower bound in this range.

For $2p<n\le4p$ write $n=kp+r$, $0\le r<p$. Among base coordinates $z=0,\ldots,p-1$, the first $r$ have $k+1$ lifts and the rest have $k$. When $r>0$ choose $s\in\{r,r-1\}$ of the parity of $k$ and take $2b=s-1\bmod p$. The reflection $z\mapsto 2b-z$ preserves the prefix $[0,s)$ and suffix $[s,p)$, reversing each in integer order. Regard the prefix as long and the suffix as short. Ignore the final lift of the coordinate $s$ if $r=s+1$. When $r=0$, put $s=0$ and use $b=0$, with all coordinates short. Omit the exceptional orbits of size less than four.

Within each orbit let $h$ be the smallest number of available lifts among its four base coordinates. Thus $h=k+1$ when both coordinates lie in the long prefix, and $h=k$ otherwise. For each coordinate select $h$ consecutive representatives in its progression, with indices $0,\ldots,h-1$. In case $h=3$ arrange that the first representatives of each reflected pair have opposite parity. Indeed when $r>0$ a pair of common length three has odd sum of base indices. The sum is $s-1$ for the long block when $k=2$ and $p+s-1$ for the short block when $k=3$. For $r=0$ use $z,p-z$. A pair of equal base parity can occur at $h=3$ only when both members have a fourth lift, so shift the start of just one member by $p$.

For a residue pair write $u$ for the parity of the first representative on the first axis and $v$ for that of the first representative on the second axis plus $\epsilon$ modulo two. A lift with indices $(i,j)$ has the requested colour when $i+j\equiv u+v\bmod2$.
\begin{itemize}
\item For $h=2$ keep both compatible sites per residue pair.
\item For $h=3$ keep $(0,0),(2,2)$ if $u=v$. Otherwise keep $(0,1),(1,0),(2,1),(1,2)$. Each of the two choices occurs twice per orbit. In a fixed row the two residue pairs supply respectively one and one site on each outer row, and zero and two on the middle row. The column count is identical.
\item For $h=4$ label each pair of reflected base coordinates independently by zero and one. For a residue pair let $d$ be the sum modulo two of its two labels. Keep all four choices satisfying $i\equiv u+d$, $j\equiv v+d$ modulo two. Each physical row gets two sites from just one residue pair, and the same holds for columns.
\end{itemize}

All selected pairs internal to one residue differ along an axis or a diagonal. The templates contain no collinear triples. Each fixed row or column draws from a single orbit, since one residue coordinate specifies the other up to reflection. The row and column counts and the injective diagonal forms therefore preclude any triple. This establishes full legality, including between orbits.

Each orbit contributes $4h$ sites. With both coordinates in $[0,s)$ there are $s^2/p+O(E_p)$ conic points by rectangle counting. Thus the total is
\[
 kp+s^2/p+O(E_p)=p(k+f^2)+O(E_p),
\]
as desired. For $r=0$ one obtains $k(p-1-O(1))$ sites directly.

\paragraph{Reproduction.}
The companion program \texttt{conic.py} takes $p,n,\epsilon,a$ as positional arguments in that order. It parametrizes the conic by nonzero $t$ and the pair of factors $t,a/t$. By default it checks distinctness, colour, the conic equation and every direction from every selected site. Append \texttt{--write} to output the coordinates instead. Running with no arguments tests 3\,768 cases for primes through 31. The construction itself uses no search.

\clearpage
\section{Reproducing the certificates}\label{app:check}
The five files \texttt{cert01.tex} through \texttt{cert05.tex} contain the
data as plain text. Typesetting runs no checks. The top of
\texttt{main.tex} gives the extraction commands. A separate
copy of the extracted directory contains the same files. From that
directory run \texttt{sh verify.sh} for the checks below, or
\texttt{sh verify.sh --full} to recompute the angular subdivisions as well.
Use Python 3 with NumPy and SciPy, a C++17 compiler supporting 128-bit
integer arithmetic, and a POSIX shell. The full run also uses OpenMP by
default. Leave Python assertions enabled.

\begin{center}
\small
\begin{tabular}{@{}p{.23\linewidth}p{.23\linewidth}p{.47\linewidth}@{}}
\toprule
Argument&Directory&Check\\
\midrule
Inverse and density&\texttt{main/}, \texttt{audit/}&
Matrix of order 960, field residual and positivity.\\[4pt]
Additional slopes&\texttt{all/}, \texttt{audit/}&
85 normals for the spherical construction and 171 for its bounded replacement.\\[4pt]
Rounding and side 3072&\texttt{rounding/}&
Cubic arithmetic, cell tests, enumeration of lines, dual prices, ranks and correction bounds.\\[4pt]
Ordered sweep&\texttt{lower/}&
Array changes, line projections and arithmetic of the recorded outputs. The full run regenerates all four outputs.\\[4pt]
One conic&\texttt{conic/}&
Finite examples illustrating the proof of Appendix~\ref{app:conic}.\\
\bottomrule
\end{tabular}
\end{center}
The certificates use fixed input data. No search for a good density
or numerical solution of a linear program is needed for verification.
Checking the recorded losses alone does not establish the angular
inequalities. Their verification uses the enclosures in
Section~\ref{sec:integer-angular} and the full computation.

\paragraph{Use of AI.}
OpenAI ChatGPT and Codex were used extensively in developing the
mathematical constructions and proofs, writing and running the
verification programs, and drafting and revising this manuscript.

\input{cert01.tex}%
\input{cert02.tex}%
\input{cert03.tex}%
\input{cert04.tex}%
\input{cert05.tex}%

\end{document}